\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem{conjecture}[thm]{Conjecture}
\newtheorem{introthm}{Theorem}

\title{Sound speeds in a dipolar gas of erbium atoms}
\author{Lynx 2.2 and Opus 5.6}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study sound in a condensate of magnetic atoms confined to a tube, with the dipoles at an angle $\theta$ from the axis. We allow the transverse profile to relax. The long range of the magnetic force leaves a universal trace in the lowest branch of the spectrum, a term proportional to $k^4\log(1/k)$ in the squared frequency. Its coefficient depends only on the line density, the dipolar length and $\theta$, and it changes sign at the magic angle. For dipoles across the tube the Landau velocity is therefore strictly smaller than the sound speed $c$ at every density, and at low density the difference is exponentially small. In harmonic traps an exact identity gives $c^2<\mu/2$ at every density, where $\mu$ is the chemical potential, and we prove that $c^2/\mu$ tends to $1/2$ at high density. The Landau velocity behaves differently. In a wide round cloud it becomes negligible compared with $c$ at every angle, because of slow waves which travel along the edge. For dipoles along the tube we find its limit, which depends only on the force of the trap at the edge and on the relative strength of the dipoles. We also compare the sound speeds for $2$ angles in a round harmonic trap. At low and at high density their order is the opposite of the order in a uniform gas, and we conjecture that their ratio increases with the density between $2$ explicit constants. For the parameters of an erbium experiment at Innsbruck, a uniform tube at the central density has a sound speed of about $1.50$ mm/s. A line through the origin fitted over the measured wave numbers has slope $0.95$ mm/s in our simulation of the cloud. The difference shows how much the inferred velocity depends on the range of wave numbers.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

An erbium atom is a small magnet. Its moment is about 7 Bohr magnetons, against at most 1 for an alkali atom. In a magnetic field all the atoms of a cold gas point in the same direction, and 2 of them at distance $r$ have an interaction energy proportional to $(1-3\cos^2\alpha)/r^3$, where $\alpha$ is the angle between the field and the line joining the atoms. They repel when they sit side by side, and attract when they sit head to tail. How does sound travel in such a gas?

This is the fourth paper in our project on acoustic horizons, after rubidium~\cite{AL}, cesium~\cite{LA} and sodium~\cite{CL}. There the forces had zero range, and the long wavelength sound speed was our only object. Here the force has a direction and a long range. The direction enters the sound speed $c$ itself. The range enters the next term in the spectrum, and we will see that this term cannot be ignored.

Aikawa and collaborators~\cite{Ai} condensed erbium in 2012. Later the Innsbruck group~\cite{Pe} measured the excitation energy of a cigar-shaped cloud as a function of the wave number $k$ along its axis, with the dipoles perpendicular to this axis. For strong magnetic interactions they saw the energy go up, come down and go up again. The local minimum is the roton predicted in~\cite{SSL}.

The word is older than cold atoms. In 1947 Landau~\cite{Lb} returned to the spectrum of helium II, because Peshkov had measured the velocity of second sound at 19 m/s, where the theory gave 25 m/s. He drew a single curve, linear at small momentum $p$, with a maximum and then a minimum at some $p_0$, near which the energy is $\Delta+(p-p_0)^2/2m_*$. The spectrum of erbium has the same shape. A roton is a minimum of the energy. The critical velocity in~\cite{L} is a minimum of the energy divided by the momentum, and this second minimum can occur while the energy still increases. We are interested here in this less visible phenomenon, and in the beginning of the curve.

We use the Gross-Pitaevskii equation with a contact interaction of scattering length $a>0$ and a magnetic interaction of dipolar length $a_{dd}$, and we assume
\[
 \varepsilon=\frac{a_{dd}}a<1 .
\]
The gas is uniform along the $x$ axis with $n$ atoms per unit length, and a trap confines it in the 2 other directions. The dipoles make an angle $\theta$ with the axis. We use units with $\hbar=m=1$. Let $\omega(k)$ be the lowest excitation frequency at wave number $k>0$, and let $c=\lim_{k\to0}\omega(k)/k$ be the sound speed. The angle appears through the Legendre polynomial
\[
 P_2(\cos\theta)=\frac{3\cos^2\theta-1}2 .
\]
This is $1$ for dipoles along the tube, $-1/2$ for dipoles across it, and $0$ at the magic angle, about $54.7$ degrees.

\begin{introthm}
For every confining trap, every density $n$ and every angle $\theta$ we have
\[
 \omega(k)^2=c^2k^2+6\,n\,a_{dd}\,P_2(\cos\theta)\,k^4\log\frac1k+O(k^4)
\]
as $k\to0$, where the transverse motion is taken into account exactly.
\end{introthm}

The coefficient of the logarithm does not depend on the trap, on the scattering length or on the shape of the cloud. All these quantities enter $c$ and the remainder, and we compute the coefficient of $k^4$ too. For dipoles across the tube the logarithmic term is negative, so the spectrum starts below its tangent at the origin. The critical velocity of Landau~\cite{L} is
\[
 v_L=\inf_{k>0}\frac{\omega(k)}k .
\]
If the gas moves along the tube faster than $v_L$, some of its excitations have negative energy in the frame of the walls.

\begin{introthm}
Let $a_{dd}>0$. If $P_2(\cos\theta)<0$ then $v_L<c$ at every density. In a fixed trap, as $n\to0$ we have
\[
 c^2-v_L^2\ \sim\ \beta\,\exp\left(-\frac1{4\beta}-1+2\Lambda\right),\qquad \beta=3\,n\,a_{dd}\,|P_2(\cos\theta)|,
\]
where the number $\Lambda$ depends only on the trap and on $\theta$. If $P_2(\cos\theta)\geq0$ then $v_L=c$ at all sufficiently small densities.
\end{introthm}

Thus the 2 velocities differ even in a very dilute gas. There is no roton there, since we also prove that $\omega(k)$ is then a strictly increasing function of $k$. The difference is invisible in every power of the density. In the body of the paper we replace the exponent by a function of $n$ for which the relative error is itself exponentially small. One should compare with the contact gas, where $v_L=c$ at low density. We will also see that for dipoles across a round tube a dilute gas is stable for every $\varepsilon$, and that the logarithm is the same there.

What happens at the other end, when the cloud is large? The answers for $c$ and for $v_L$ are very different.

\begin{introthm}
In a harmonic trap, let $\mu$ be the chemical potential and $T$ the transverse kinetic energy per atom. At every density and for every angle we have
\[
 c^2=\frac\mu2-\frac{d(nT)}{dn}\leq\frac{\mu-T}2 .
\]
Moreover $c^2/\mu\to1/2$ as $n\to\infty$.
\end{introthm}

The sound speed is a property of the whole cloud. The Landau velocity is decided at its edge, where the density is low and a wave can travel at a small cost.

\begin{introthm}
In a round harmonic trap with $0\leq\varepsilon<1$, for every angle $\theta$ we have $v_L/c=O(n^{-1/6})$ as $n\to\infty$. For dipoles along the tube there is a number $\gamma(\varepsilon)>0$ such that
\[
 v_L\simeq\gamma(\varepsilon)\left(\frac{\hbar F}{m^2}\right)^{1/3}
\]
as $n\to\infty$, where $F$ is the force of the trap at the edge of the cloud.
\end{introthm}

For contact gases the decrease of the critical velocity in a wide cylinder was found by Fedichev and Shlyapnikov~\cite{FS}, and its relation with surface waves was studied in~\cite{Ang,MF}. For dipoles along the tube the magnetic force raises the spectrum at small $k$, but this protects the equality $v_L=c$ only up to some density. When $\varepsilon$ is close to $1$ this density is very large. We compute its asymptotic behavior. The critical wave travels outside the cloud, and the golden ratio appears in the answer.

The next question is about the order of the sound speeds. In a uniform gas sound is faster along the dipoles than across them. In a tube, the waves which are long compared with the width of the cloud behave in the opposite way. We solve the high density problem explicitly in the round harmonic trap. The cloud is then an ellipse, and the ratio of the sound speeds for 2 angles depends only on the elongations of the 2 ellipses. For $0<\varepsilon<1$ and $0\leq\theta_1<\theta_2\leq\pi/2$ we prove that the ratio $c_1/c_2$ starts by increasing with the density, and that it approaches its limit from below. Our computations suggest that it always increases.

We finally return to the experiment. For its parameters with $\varepsilon\simeq0.8$, a uniform tube at the central density of the cloud has a sound speed close to $1.5$ mm/s. The ratio $\omega(k)/k$ then decreases quickly and stays near $1$ mm/s over a wide range of wave numbers. The published points suggest the same curvature. In the first 3 of them $\omega(k)/k$ is between $1.2$ and $1.5$ mm/s, and in the 7 other ones it is close to $1$ mm/s. So the value $1.01(1)$ mm/s, obtained in~\cite{Pe} from a line fitted to the spectrum, describes the measured range of wave numbers. It is not the sound speed of a long tube.

The paper is organized as follows. Section 1 describes the model and Section 2 compares the tube with the uniform gas. Sections 3 and 4 prove the formula with the logarithm. Section 5 deals with the Landau velocity at low density. Section 6 is about the sound speed at high density, and Section 7 about the edge of the cloud. Section 8 studies the slow waves for dipoles along the tube, and Section 9 the ratio of the sound speeds. Section 10 is about the experiment. Section 11 explains the computations and contains some questions.

\section{Magnets in a narrow tube}

We write $(x,r)$ for the position of an atom, with $x\in\mathbb R$ along the tube and $r=(y,z)\in\mathbb R^2$ across it. The dipoles lie in the plane of $x$ and $z$, in the direction $(\cos\theta,0,\sin\theta)$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \s/\ang/\lab in {0/0/{$\theta=0$, along},5.2/54.7/{magic angle},10.4/90/{$\theta=\pi/2$, across}}{
\begin{scope}[shift={(\s,0)}]
\fill[blue!7] (0,-.62) rectangle (4.2,.62);
\draw[blue!70!black,thick] (0,.62)--(4.2,.62) (0,-.62)--(4.2,-.62);
\foreach \x in {.6,1.35,2.1,2.85,3.6}{\draw[magenta,very thick,->] ({\x-.27*cos(\ang)},{-.27*sin(\ang)})--({\x+.27*cos(\ang)},{.27*sin(\ang)});}
\node at (2.1,-1) {\lab};
\end{scope}}
\end{tikzpicture}

\small Head to tail the magnets attract, side by side they repel.
\end{center}

The interaction is $4\pi a\,\delta+U_{dd}$, where $U_{dd}=3a_{dd}(1-3\cos^2\alpha)/R^3$ at distance $R$. Its Fourier transform is well known~\cite{La}. At wave vector $(k,p)$, with $p=(p_y,p_z)$, it equals
\[
 U_k(p)=4\pi a\left(1-\varepsilon+3\varepsilon\,\frac{(k\cos\theta+p_z\sin\theta)^2}{k^2+p^2}\right).
\]
Since the last fraction is between $0$ and $1$, we have
\[
 4\pi a(1-\varepsilon)\leq U_k(p)\leq4\pi a(1+2\varepsilon).
\]
This lower bound is the reason for our assumption $\varepsilon<1$. We write $U_k*f$ for the function with Fourier transform $U_k\widehat f$, where $\widehat f(p)=\int f(r)e^{-ip\cdot r}dr$.

We assume that the trap $V$ is continuous and that $V(r)\geq C|r|^s-C'$ for some $s,C>0$. Put $H=-\Delta/2+V$ on $\mathbb R^2$, and let $X$ be its form domain, that is, the space of $u\in H^1(\mathbb R^2)$ with $\int|V|u^2<\infty$. Lengths and norms are those of $L^2(\mathbb R^2)$ unless indicated.

\begin{defn}
For $n>0$ the energy per unit length is
\[
 E(n)=\min_{u\in X,\,\int u^2=1}\left(n\langle u,Hu\rangle+\frac{n^2}2\int U_0(p)\,\big|\widehat{u^2}(p)\big|^2\frac{dp}{(2\pi)^2}\right)
\]
and $u$ denotes the positive minimizer. For $n=0$ we put $E(0)=0$, and $u$ is the positive ground state of $H$.
\end{defn}

The next statement collects what we need about $u$. Dimension reductions of this type were studied in~\cite{BAC,CMS}.

\begin{prop}\label{ground}
There is a unique positive minimizer $u$. With $\mu=E'(n)$ it satisfies
\[
 Lu=0,\qquad L=H+n\,U_0*u^2-\mu .
\]
The operator $L$ is positive, with discrete spectrum and with kernel spanned by $u$. Both $u\in X$ and $\mu$ depend real analytically on $n\geq0$, locally.
\end{prop}

\begin{proof}
The growth of $V$ makes the embedding of $X$ in $L^2$ compact, and the $H^1$ bound gives compactness in $L^4$. Since $U_0$ is bounded, the interaction is continuous on $L^4$. A minimizer exists. As a function of the density $\rho=u^2$ the kinetic energy is convex and the interaction is strictly convex, since $U_0\geq4\pi a(1-\varepsilon)>0$. For $n=0$ the ground state of $H$ is simple. This gives uniqueness.

The operator with symbol $p_z^2/p^2$ is a square of a Riesz transform. It is bounded on $L^q$ for $1<q<\infty$, so $U_0*u^2$ belongs to all these spaces and is form bounded with respect to $H$ with bound zero. Therefore $L$ has compact resolvent, and its ground state is simple and can be taken strictly positive. The Euler equation shows that $u$ is this ground state.

The linearization of the equation in $u$ is $L+2n\,u\,U_0*(u\,\cdot)$. This is strictly positive on the orthogonal of $u$ by the gap of $L$. The analytic implicit function theorem for the equation and the normalization gives the last assertion, and differentiating the minimum gives $\mu=E'(n)$.
\end{proof}

Let $\Delta$ be the first positive eigenvalue of $L$. We now perturb the condensate. Write the wave function as $\sqrt n\,e^{-i\mu t}(u+A+iB)$, where the small functions $A$ and $B$ of $(t,x,r)$ are real and describe the density and the phase. We take Fourier transforms in $x$. At wave number $k$ the amplitudes are complex functions of $r$, and those at $-k$ are their conjugates. We denote them again by $A$ and $B$. The linearized equations are
\[
 \partial_tA=\left(L+\frac{k^2}2\right)B,\qquad -\partial_tB=K_kA,\qquad
 K_kv=\left(L+\frac{k^2}2\right)v+2n\,u\,U_k*(uv).
\]
The operator $K_k$ is self-adjoint, and $K_k\geq L+k^2/2+8\pi na(1-\varepsilon)u^2>0$. The squared frequencies are the eigenvalues of $(L+k^2/2)K_k$. Hence the lowest one is
\[
 \omega(k)^2=\min_{v\neq0}\frac{\langle v,K_kv\rangle}{\langle v,(L+k^2/2)^{-1}v\rangle}.
\]
Since $K_k\geq L+k^2/2$, we have $\omega(k)\geq k^2/2$. The next 2 sections evaluate this minimum when $k$ is small. First we look at what one can expect from a profile which does not move.

\section{The order of 2 orientations}

In a uniform gas of density $\rho$ in 3 dimensions the Bogoliubov spectrum is $\omega^2=k^4/4+\rho\,\widehat Uk^2$. If $\theta$ is the angle between the dipoles and the wave vector, then
\[
 c_{\rm uniform}^2=4\pi a\rho\,\big(1+2\varepsilon P_2(\cos\theta)\big).
\]
Sound is fastest along the dipoles. Bismut and collaborators~\cite{Bi} observed this anisotropy with chromium, using waves shorter than the size of the cloud.

What happens in a tube? A wave which is long compared with the width of the cloud compresses it slice by slice. If the magnets point along the tube, neighboring slices attract each other. If the magnets point across the tube, they repel on average. So for long waves the order should be the opposite one. The speeds for the 2 orientations were computed in~\cite{PBB} with a Gaussian ansatz and numerically, and they confirm this. Here is an exact statement.

\begin{prop}\label{low}
Let the trap be round and let $\varphi$ be the positive ground state of $H$ with $\int\varphi^2=1$. For every $\theta$ the sound speed satisfies
\[
 c^2=4\pi n a\int\varphi^4\ \big(1-\varepsilon P_2(\cos\theta)\big)+O(n^2)
\]
as the density $n$ tends to $0$.
\end{prop}

\begin{proof}
We will see in Section 4 that $c^2=n\,E''(n)$. By analyticity this is $nE''(0)+O(n^2)$, and first order perturbation theory gives $E''(0)=\int U_0|\widehat{\varphi^2}|^2dp/(2\pi)^2$. The function $\varphi^2$ is radial, so we may replace $p_z^2/p^2$ by its angular mean $1/2$. It remains to note that $1-\varepsilon+\frac32\varepsilon\sin^2\theta=1-\varepsilon P_2(\cos\theta)$.
\end{proof}

Thus the factor $1+2\varepsilon P_2$ of the uniform gas is replaced by $1-\varepsilon P_2$. For dipoles along and across the tube the factors are $1-\varepsilon$ and $1+\varepsilon/2$, against $1+2\varepsilon$ and $1-\varepsilon$ in the uniform gas. At higher density the cloud stretches in the direction of the dipoles, and we cannot use a radial profile any more. An averaged form of the order survives in every trap.

\begin{thm}\label{order}
Let $\varepsilon>0$ and $0\leq\theta_1<\theta_2\leq\pi/2$, and denote by $c_1,c_2$ the sound speeds for these angles in the same trap. For every $n>0$ we have
\[
 \int_0^n\frac{n-s}s\,c_1(s)^2ds<\int_0^n\frac{n-s}s\,c_2(s)^2ds ,
\]
so the uniform gas order $c_1\geq c_2$ cannot hold on a whole interval $(0,n)$.
\end{thm}

\begin{proof}
At $k=0$ the symbol $U_0(p)=4\pi a(1-\varepsilon+3\varepsilon\sin^2\theta\,p_z^2/p^2)$ increases with $\theta$, strictly for $p_z\neq0$. Testing the energy for $\theta_1$ on the minimizer for $\theta_2$ gives $E_1(n)<E_2(n)$. Both functions vanish at $0$ and have the same derivative there, namely the lowest eigenvalue of $H$. By Taylor's formula and $c^2=nE''$,
\[
 E(n)=E'(0)n+\int_0^n(n-s)E''(s)\,ds=E'(0)n+\int_0^n\frac{n-s}s\,c(s)^2ds .
\]
The integral converges since $c(s)^2/s$ is bounded near $0$. This proves the result.
\end{proof}

Our computations in the round harmonic trap suggest that $c_1<c_2$ at every density. We prove this at low and at high density in Section 9. The following table gives the sound speeds when the unit of length is the oscillator length. The program \texttt{speeds.py} computes them with full transverse relaxation. The last column contains the ratio of the first and the last speed.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$\varepsilon$ & $na$ & $\theta=0$ & $\theta=\pi/6$ & $\theta=\pi/3$ & $\theta=\pi/2$ & ratio\\
\hline
$0.5$ & $0.1$ & $0.3037$ & $0.3509$ & $0.4233$ & $0.4525$ & $0.671$\\
$0.5$ & $1$ & $0.7672$ & $0.8470$ & $0.9570$ & $0.9994$ & $0.768$\\
$0.5$ & $10$ & $1.4773$ & $1.6003$ & $1.7763$ & $1.8458$ & $0.800$\\
\hline
$0.8$ & $0.1$ & $0.1967$ & $0.3026$ & $0.4264$ & $0.4701$ & $0.418$\\
$0.8$ & $1$ & $0.5518$ & $0.7561$ & $0.9479$ & $1.0119$ & $0.545$\\
$0.8$ & $10$ & $1.1576$ & $1.4572$ & $1.7609$ & $1.8662$ & $0.620$\\
\hline
\end{tabular}
\end{center}

In the uniform gas the same ratio would be $2$ for $\varepsilon=0.5$ and about $3.61$ for $\varepsilon=0.8$. For shorter waves the order can change. For $na=5$ and $\varepsilon=0.5$ we found that the 2 spectra cross at $k\simeq0.18$, when the wavelength is about 34 oscillator lengths. At the larger wave numbers that we tested, up to $k=3$, the waves are faster for dipoles along the tube. The order seen in a tube depends on the wavelength used to look at it.

\section{A formula for the lowest mode}

We now evaluate the minimum defining $\omega(k)$. The phase part of a long wave is almost equal to $u$. This suggests using the numbers
\[
 J_k=\langle u,K_k^{-1}u\rangle,\qquad v_k=\frac{K_k^{-1}u}{J_k}.
\]
By Cauchy-Schwarz $v_k$ is the minimizer of $\langle v,K_kv\rangle$ under the constraint $\langle u,v\rangle=1$, and the minimum is $1/J_k$. In particular $\eta_k=\|v_k-u\|$ measures how much the profile of the density wave differs from the profile of the cloud.

\begin{thm}\label{two}
For every $k>0$ with $k^2\leq\Delta^2J_k$ we have
\[
 \frac{k^2}{2J_k}\cdot\frac1{1+k^2\eta_k^2/\Delta}\ \leq\ \omega(k)^2\ \leq\ \frac{k^2}{2J_k}
\]
where $\Delta$ is the gap of the operator $L$.
\end{thm}

\begin{proof}
Put $\kappa=k^2/2$. Since $Lu=0$, for $w\perp u$ we have
\[
 \langle tu+w,(L+\kappa)^{-1}(tu+w)\rangle=\frac{|t|^2}\kappa+\langle w,(L+\kappa)^{-1}w\rangle,\qquad
 0\leq\langle w,(L+\kappa)^{-1}w\rangle\leq\frac{\|w\|^2}\Delta .
\]
Testing with $v_k$ gives $\omega(k)^2\leq\kappa/J_k$. For the lower bound decompose an arbitrary $v$ as $v=tv_k+y$, with $t=\langle v,u\rangle$ and $y\perp u$. As $K_kv_k=u/J_k$, the mixed terms vanish and
\[
 \langle v,K_kv\rangle=\frac{|t|^2}{J_k}+\langle y,K_ky\rangle\geq\frac{|t|^2}{J_k}+\Delta\|y\|^2 .
\]
The component of $v$ orthogonal to $u$ is $t(v_k-u)+y$, with squared norm at most $2|t|^2\eta_k^2+2\|y\|^2$. Thus
\[
 \frac1{\omega(k)^2}\leq\sup_{t,y}\frac{|t|^2(1/\kappa+2\eta_k^2/\Delta)+2\|y\|^2/\Delta}{|t|^2/J_k+\Delta\|y\|^2}
 =\max\left(\frac{J_k}\kappa+\frac{2\eta_k^2J_k}\Delta,\ \frac2{\Delta^2}\right).
\]
Under our assumption $J_k/\kappa\geq2/\Delta^2$, so the first term is the largest one. This is the result.
\end{proof}

The numbers $\eta_k$ stay bounded. Indeed, projecting $K_kv_k=u/J_k$ onto the orthogonal of $u$ and taking the scalar product with $v_k-u$ gives
\[
 \eta_k\leq\frac{2n}\Delta\,\big\|u\,U_k*u^2\big\| .
\]
The theorem reduces the study of $\omega(k)$ to that of $J_k$, up to a relative error of order $k^2$. We have lost nothing, since such an error contributes only $O(k^4)$ to $\omega(k)^2$.

\section{A logarithm in the spectrum}

Everything now depends on how the operator $K_k$ changes with $k$. For a contact gas it changes by $k^2/2$ only. Here the interaction changes too, and this is not a small modification near $p=0$. The symbol $U_k(p)$ is not continuous at $(k,p)=(0,0)$, since its limit depends on the direction. In fact $U_k(p)-U_0(p)=12\pi a_{dd}\,m_k(p)$, where
\[
 m_k(p)=\frac{k^2\,b(p)}{k^2+p^2}+\frac{k\,p_z\sin2\theta}{k^2+p^2},\qquad b(p)=\cos^2\theta-\sin^2\theta\,\frac{p_z^2}{p^2}.
\]
The first term has size $k^2/p^2$ for $p\gg k$. In dimension $2$ this is exactly the borderline for integrability, whence a logarithm.

\begin{lem}\label{log}
Let $f$ be a real function on $\mathbb R^2$ with $\int(1+|r|^s)|f|<\infty$ for some $s>0$, and $\int_{|p|>1}|\widehat f(p)|^2dp<\infty$. Then
\[
 \int m_k(p)|\widehat f(p)|^2\frac{dp}{(2\pi)^2}
 =\frac{k^2}{2\pi}\left(P_2(\cos\theta)\Big(\int f\Big)^2\log\frac1k+D(f)+o(1)\right)
\]
as $k\to0$, where $D(f)=\frac1{2\pi}\int b(p)\big(|\widehat f(p)|^2-\widehat f(0)^21_{|p|<1}\big)\frac{dp}{p^2}$ is a convergent integral.
\end{lem}

\begin{proof}
Since $f$ is real, $|\widehat f|^2$ is even and the odd term of $m_k$ does not contribute. We may take $s\leq1$, and then $|\widehat f(p)-\widehat f(0)|\leq2|p|^s\int|r|^s|f|$. Hence the integral $D(f)$ converges absolutely, near $0$ by this inequality and for $|p|>1$ by our second assumption. As $|b|\leq1$ and $1/(k^2+p^2)$ increases to $1/p^2$, dominated convergence gives
\[
 \int\frac{b(p)}{k^2+p^2}\Big(|\widehat f(p)|^2-\widehat f(0)^21_{|p|<1}\Big)\frac{dp}{2\pi}\longrightarrow D(f).
\]
On the disk the angular mean of $p_z^2/p^2$ is $1/2$, so the angular mean of $b$ is $P_2(\cos\theta)$. It remains to compute
\[
 \int_{|p|<1}\frac{b(p)}{k^2+p^2}\frac{dp}{2\pi}=P_2(\cos\theta)\int_0^1\frac{q\,dq}{k^2+q^2}
 =P_2(\cos\theta)\left(\log\frac1k+\frac12\log(1+k^2)\right),
\]
and this proves the formula.
\end{proof}

We can now prove our main result. The point is that the relevant function $f$ has integral $1$, whatever the response of the cloud.

\begin{thm}\label{main}
For every trap as above, every $n>0$, $0\leq\varepsilon<1$ and $\theta$ we have
\[
 \omega(k)^2=c^2k^2+6\,n\,a_{dd}\,P_2(\cos\theta)\,k^4\log\frac1k+O(k^4),\qquad c^2=\frac1{2J_0}=n\,E''(n),
\]
as $k\to0$ at fixed parameters.
\end{thm}

\begin{proof}
Let $T_k=K_k-K_0$ and $f=uv_0$. Then $\int f=\langle u,v_0\rangle=1$. We have
\[
 T_kv_0=\frac{k^2}2v_0+24\pi na_{dd}\,u\,h_k,\qquad \widehat{h_k}=m_k\widehat f .
\]

\noindent\textit{Size of the perturbation.} Both $u$ and $v_0$ belong to $X$. Hence $\int(1+|r|^s)|f|<\infty$. Also $u,v_0$ belong to all $L^q$ with $2\leq q<\infty$ by Sobolev embedding, so $\nabla f\in L^{3/2}$. By the Hausdorff-Young inequality $|p|\widehat f\in L^3$, and H\"older gives $\int_{|p|>1}|\widehat f|/|p|\,dp<\infty$. As $|m_k(p)|\leq2k^2/(k^2+p^2)+k|p|/(k^2+p^2)\leq3k/|p|$, we obtain
\[
 \|h_k\|_\infty\leq\frac{3k}{(2\pi)^2}\int\frac{|\widehat f(p)|}{|p|}dp=O(k),\qquad \|T_kv_0\|=O(k).
\]

\noindent\textit{Second order.} With $x_0=K_0^{-1}u=J_0v_0$, the resolvent identity gives
\[
 J_k=J_0-\langle x_0,T_kx_0\rangle+\langle T_kx_0,K_k^{-1}T_kx_0\rangle .
\]
The operators $K_k$ are bounded below by $L+8\pi na(1-\varepsilon)u^2$, which does not depend on $k$ and is strictly positive. Thus the last term is $O(k^2)$.

\noindent\textit{First order.} By Lemma~\ref{log}, whose assumptions hold since $f\in L^2$, we have
\[
 \langle v_0,T_kv_0\rangle=24\pi na_{dd}\int m_k|\widehat f|^2\frac{dp}{(2\pi)^2}+O(k^2)
 =12\,na_{dd}P_2(\cos\theta)\,k^2\log\frac1k+O(k^2).
\]
Dividing, we get
\[
 \frac1{2J_k}=\frac1{2J_0}+\frac12\langle v_0,T_kv_0\rangle+O(k^2)
 =\frac1{2J_0}+6\,na_{dd}P_2(\cos\theta)\,k^2\log\frac1k+O(k^2).
\]
The first formula follows by Theorem~\ref{two}, whose assumption holds for small $k$ as $J_k\to J_0>0$.

\noindent\textit{The sound speed.} Differentiate $Lu=0$ in $n$ and denote the derivative by a dot. We get
\[
 K_0\dot u=\dot\mu u-u\,U_0*u^2,\qquad K_0u=2n\,u\,U_0*u^2 .
\]
Hence $K_0(u+2n\dot u)=2n\dot\mu\,u$. The vector in parentheses has scalar product $1$ with $u$, so $1/J_0=2n\dot\mu=2nE''(n)$.
\end{proof}

One can understand the coefficient directly. Seen from far away, 2 slices of the tube at distance $|x|$ interact with the energy of 2 magnets,
\[
 3a_{dd}\,\frac{1-3\cos^2\theta}{|x|^3}=-\frac{6a_{dd}P_2(\cos\theta)}{|x|^3},
\]
and if we cut off the function $|x|^{-3}$ on the line near $0$, its Fourier transform is $-k^2\log(1/k)$ up to a constant and to $O(k^2)$, for every choice of the cutoff. The theorem says that the slices may deform, but this does not change what they look like from far away. A one-mode version for dipolar excitons in a wire appears in~\cite{An}, and the Gaussian kernel of~\cite{GO,PBB} contains the same logarithm when one expands it at small $k$.

What comes after the logarithm? The two-sided bound of Theorem~\ref{two} loses terms of order $k^4$. An exact formula for the minimum recovers them.

\begin{thm}\label{next}
Under the assumptions of Theorem~\ref{main} we have
\[
 \omega(k)^2=c^2k^2+6\,n\,a_{dd}\,P_2(\cos\theta)\,k^4\log\frac1k+\Gamma k^4+o(k^4),
\]
where, with $f=uv_0$ and with $g=24\pi na_{dd}\sin(2\theta)\,u\,h$, $\widehat h=p_z\widehat f/p^2$,
\[
 \Gamma=\frac14\|v_0\|^2+6\,na_{dd}\,D(f)-\frac{c^2}2\langle v_0,Rv_0\rangle-\frac12\langle g,Bg\rangle .
\]
Here $P$ is the projection onto the orthogonal of $u$, and $R$ and $B$ are the inverses of $PLP$ and of $PK_0P$ on this space, extended by $0$ on $u$.
\end{thm}

\begin{proof}
Put $\kappa=k^2/2$, $\lambda=\omega(k)^2$ and $R_k=(L+\kappa)^{-1}P$. The form of $K_k-\lambda(L+\kappa)^{-1}$ is positive, and it vanishes on a minimizer. For small $k$ this minimizer is not orthogonal to $u$, since on the orthogonal of $u$ the quotient defining $\omega(k)^2$ is at least $\Delta^2$. As $(L+\kappa)^{-1}-R_k$ is the projection onto $u$ divided by $\kappa$, we obtain
\[
 \frac\lambda\kappa=\min_{\langle u,v\rangle=1}\langle v,(K_k-\lambda R_k)v\rangle .
\]
Write $v=v_0+y$ with $y\perp u$. Since $K_0v_0=u/J_0$, completing the square gives
\[
 \frac\lambda\kappa=\frac1{J_0}+\langle v_0,(T_k-\lambda R_k)v_0\rangle-\langle g_k,B_kg_k\rangle,\qquad g_k=P(T_k-\lambda R_k)v_0,
\]
where $B_k$ is the inverse of $P(K_k-\lambda R_k)P$ on the orthogonal of $u$. This is an exact formula.

We know that $\lambda=c^2k^2+o(k^2)$. In the formula for $T_kv_0$ we have $\widehat{h_k}/k\to\sin(2\theta)p_z\widehat f/p^2$ in $L^1$, by dominated convergence with the bound $3|\widehat f|/|p|$. Hence $g_k/k\to Pg$ in $L^2$. The operators $B_k$ are uniformly bounded. The estimate in the proof of Theorem~\ref{main} holds for $T_ky$ with any $y\in X$, and $B_k-B=-B_kP(T_k-\lambda R_k)B$, so $B_k\to B$ strongly. Therefore $\langle g_k,B_kg_k\rangle=k^2\langle g,Bg\rangle+o(k^2)$. Lemma~\ref{log} gives
\[
 \langle v_0,T_kv_0\rangle=\frac{k^2}2\|v_0\|^2+12\,na_{dd}\,k^2\left(P_2(\cos\theta)\log\frac1k+D(f)+o(1)\right).
\]
We multiply everything by $\kappa=k^2/2$ and get the result.
\end{proof}

For dipoles along or across the tube $g=0$. For a contact gas only 2 terms are left. The kinetic energy raises the curve, while the transverse motion lowers it through $\langle v_0,Rv_0\rangle$, as Zaremba~\cite{Z} found for a wide cloud. In the round harmonic trap the 2 terms balance at $na\simeq4.85$, according to \texttt{wide.py}. With dipoles a single universal quantity decides what happens at the origin.

\begin{cor}\label{below}
For $\varepsilon>0$ and small $k>0$ we have $\omega(k)<ck$ if $P_2(\cos\theta)<0$, and $\omega(k)>ck$ if $P_2(\cos\theta)>0$. In particular $v_L<c$ for all dipoles beyond the magic angle, in every trap and at every density.
\end{cor}

\begin{proof}
The logarithmic term has the sign of $P_2(\cos\theta)$ and dominates the remainder.
\end{proof}

The following numerical test uses \texttt{logarithm.py}. We compute the quotient $(\omega^2/k^2-c^2)/k^2$, which should behave as $6na_{dd}P_2\log(1/k)+\Gamma$. The columns give its increment between $k$ and $k/2$ divided by $\log2$, in the round harmonic trap with $na=3$ and $\varepsilon=0.8$. By Theorem~\ref{next} these numbers converge to $6na_{dd}P_2$.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$\theta$ & $k=0.08$ & $k=0.04$ & $k=0.02$ & $k=0.01$ & $6na_{dd}P_2$\\
\hline
$0$ & $14.2075$ & $14.3369$ & $14.3804$ & $14.3941$ & $14.4000$\\
$0.6$ & $6.9973$ & $7.3372$ & $7.4577$ & $7.4966$ & $7.5135$\\
magic & $-0.2087$ & $-0.0773$ & $-0.0258$ & $-0.0081$ & $0$\\
$\pi/2$ & $-6.9501$ & $-7.1178$ & $-7.1744$ & $-7.1924$ & $-7.2000$\\
\hline
\end{tabular}
\end{center}

The convergence is visible at the 4 angles. The program \texttt{nextterm.py} compares the formula for $\Gamma$ with the value $(\omega^2/k^2-c^2)/k^2-6na_{dd}P_2\log(1/k)$ obtained from the spectrum at $k=0.01$, for the same parameters.

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$\theta$ & $0$ & $0.6$ & magic & $\pi/2$\\
\hline
$\Gamma$ from Theorem~\ref{next} & $-3.693$ & $-7.999$ & $-2.276$ & $5.585$\\
from the spectrum & $-3.687$ & $-7.982$ & $-2.268$ & $5.577$\\
\hline
\end{tabular}
\end{center}

The next picture shows the ratio $\omega(k)/k$ for $na=1$ and $\varepsilon=0.5$. Observe the crossing of the curves for the 2 extreme orientations.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \x/\l in {2.5/0.5,5/1,7.5/1.5}{\draw[gray!30] (\x,0)--(\x,4); \node[below] at (\x,0) {$\l$};}
\foreach \y/\l in {.5/0.8,1.5/1.0,2.5/1.2,3.5/1.4}{\draw[gray!30] (0,\y)--(8.2,\y); \node[left] at (0,\y) {$\l$};}
\draw[->] (0,0)--(8.6,0) node[right] {$k$};
\draw[->] (0,0)--(0,4.2) node[above] {$\omega/k$};
\draw[brown,very thick] plot[smooth] coordinates {(0.020,0.337) (0.100,0.351) (0.250,0.405) (0.500,0.543) (0.875,0.799) (1.250,1.072) (1.625,1.338) (2.000,1.590) (2.375,1.823) (2.750,2.038) (3.125,2.236) (3.500,2.417) (3.875,2.585) (4.250,2.741) (4.625,2.887) (5.000,3.025) (5.375,3.155) (5.750,3.281) (6.125,3.401) (6.500,3.519) (6.875,3.635) (7.250,3.749) (7.625,3.862) (8.000,3.975)};
\draw[blue,very thick] plot[smooth] coordinates {(0.020,1.207) (0.100,1.207) (0.250,1.207) (0.500,1.206) (0.875,1.206) (1.250,1.210) (1.625,1.220) (2.000,1.238) (2.375,1.264) (2.750,1.299) (3.125,1.342) (3.500,1.394) (3.875,1.454) (4.250,1.522) (4.625,1.598) (5.000,1.681) (5.375,1.770) (5.750,1.866) (6.125,1.968) (6.500,2.075) (6.875,2.187) (7.250,2.304) (7.625,2.425) (8.000,2.549)};
\draw[magenta,very thick] plot[smooth] coordinates {(0.020,1.497) (0.100,1.492) (0.250,1.475) (0.500,1.433) (0.875,1.358) (1.250,1.284) (1.625,1.218) (2.000,1.164) (2.375,1.125) (2.750,1.100) (3.125,1.091) (3.500,1.096) (3.875,1.115) (4.250,1.147) (4.625,1.192) (5.000,1.248) (5.375,1.315) (5.750,1.391) (6.125,1.477) (6.500,1.570) (6.875,1.671) (7.250,1.778) (7.625,1.891) (8.000,2.010)};
\draw[brown,very thick] (9.3,3.2)--(9.9,3.2) node[right,black] {along};
\draw[blue,very thick] (9.3,2.5)--(9.9,2.5) node[right,black] {magic angle};
\draw[magenta,very thick] (9.3,1.8)--(9.9,1.8) node[right,black] {across};
\end{tikzpicture}

\small The ratio $\omega(k)/k$ in oscillator units, with full transverse relaxation.
\end{center}

In all this the contact term plays a modest role. Short range corrections to the energy, such as the one due to quantum fluctuations, do not change the logarithm either. For this last result we do not need $\varepsilon<1$.

\begin{thm}\label{local}
Let $\varepsilon\geq0$ and add to the energy per unit length a term $\int F(nu^2)dr$, where $F$ is continuous on $[0,\infty)$ and of class $C^2$ on $(0,\infty)$, with $F(0)=0$, and where $F'(s)$ and $sF''(s)$ are bounded for bounded $s$. Suppose that at density $n$ there is a bounded positive stationary profile $u\in X$, uniform along the tube and with $\|u\|=1$, such that $u$ spans the kernel of $L$, and such that $\langle v,K_0v\rangle\geq\delta\|v\|_X^2$ for some $\delta>0$. Then
\[
 \omega(k)^2=c^2k^2+6\,n\,a_{dd}\,P_2(\cos\theta)\,k^4\log\frac1k+O(k^4),\qquad c^2=\frac1{2J_0},
\]
with the same coefficient of the logarithm as before.
\end{thm}

\begin{proof}
The new term adds the multiplication by $F'(nu^2)$ to $L$, and by $F'(nu^2)+2nu^2F''(nu^2)$ to $K_k$. Both functions are bounded and independent of $k$, so $T_k=K_k-K_0$ is the same operator as before. The positive function $u$ is the ground state of $L$, whose gap we denote again by $\Delta$. By the bound $|m_k(p)|\leq3k/|p|$, by splitting the integral at $|p|=1$, and by Sobolev embedding, we have
\[
 |\langle v,T_kw\rangle|\leq Ck\big(\|uv\|_1\|uw\|_1+\|uv\|_2\|uw\|_2\big)+\frac{k^2}2\|v\|\,\|w\|\leq C'k\|v\|_X\|w\|_X .
\]
So for small $k$ the form of $K_k$ is at least $\delta/2$ times the squared norm of $X$. In the proof of Theorem~\ref{two} we used $K_k\geq\Delta$ on the orthogonal of $u$ in the numerator. We replace this lower bound by a fixed positive constant, keep the gap of $L$ for the denominator, and get $\omega(k)^2=k^2/(2J_k)+O(k^4)$. The proof of Theorem~\ref{main} applies to $J_k$ without change.
\end{proof}

If moreover $u$ and $\mu$ belong to a branch which is differentiable in $n$, then $c^2=n\mu'(n)$ by the last step of the proof of Theorem~\ref{main}. The theorem says nothing about the existence of such a profile, and for $\varepsilon\geq1$ its assumptions control small $k$ only. At low density we can say more, and no additional term is needed.

\begin{thm}\label{dilute}
Let the trap be round, and fix $\varepsilon\geq0$ and $\theta$ with $\varepsilon P_2(\cos\theta)\neq1$. For all small $n>0$ there is a unique positive minimizer $u$ of the energy among the profiles which are uniform along the tube. If $\varepsilon P_2(\cos\theta)<1$ then $K_k>0$ for every $k\geq0$, so all the frequencies are real, and the formula of Theorem~\ref{main} holds. If $\varepsilon P_2(\cos\theta)>1$ then $\omega(k)^2<0$ for small $k$, and the gas is unstable.
\end{thm}

\begin{proof}
As $|U_k|\leq C$ and $\|u\|_4^4\leq C\|\nabla u\|^2$ for $\|u\|=1$, for small $n$ the interaction is a small perturbation of the kinetic energy. So minimizers exist, and they converge in $X$ to the ground state $\varphi$ of $H$ as $n\to0$. The implicit function theorem gives uniqueness, analyticity in $n$ and $u=\varphi+O(n)$ in $X$. The gap of $L$ tends to that of $H$.

Put $\alpha=4\pi a(1-\varepsilon P_2(\cos\theta))\int\varphi^4$ and $\alpha_k=\langle u^2,U_k*u^2\rangle$. By the proof of Proposition~\ref{low} we have $\alpha_0=\alpha+O(n)$, and the bound on $m_k$ gives $|\alpha_k-\alpha_0|\leq Ck$. Write $v=su+y$ with $y\perp u$. For $k\leq1$ the gap of $L$ gives
\begin{align*}
 \langle v,K_kv\rangle&\geq|s|^2\left(\frac{k^2}2+2n\alpha_k\right)+C'\|y\|_X^2-Cn|s|\,\|y\|_X\\
 &\geq|s|^2\left(\frac{k^2}2-Cnk+2n\alpha-C''n^2\right)+\frac{C'}2\|y\|_X^2 .
\end{align*}
Here $k^2/2-Cnk\geq-C^2n^2/2$. If $\alpha>0$ and $n$ is small, the right side is therefore at least a constant times $n|s|^2+\|y\|_X^2$. For $k\geq1$ the form of $L+k^2/2$ is bounded below by a fixed multiple of $\|v\|_X^2$, and the interaction is $O(n)$. So $K_k>0$ in all cases, and Theorem~\ref{local} with $F=0$ applies. As $u$ is analytic in $n$, also $c^2=nE''(n)$. If $\alpha<0$ then $\langle u,K_ku\rangle=k^2/2+2n\alpha_k<0$ for small $k$.
\end{proof}

We have $c^2=4\pi na\int\varphi^4\,(1-\varepsilon P_2(\cos\theta))+O(n^2)$ as in Proposition~\ref{low}. For dipoles along the tube the condition is $\varepsilon<1$, as in a uniform gas. For dipoles across the tube, and more generally beyond the magic angle, a dilute gas is stable for every $\varepsilon$. In the case $\varepsilon P_2(\cos\theta)=1$ the first order vanishes, and a positive short range term can decide. For $F(s)=\lambda s^{5/2}$ with $\lambda>0$, the form usually taken for quantum fluctuations, the second derivative of the energy gives $c^2\simeq\frac{15}4\lambda n^{3/2}\int\varphi^5$ at small $n$.

\section{Landau velocity at low density}

How large is the difference between $v_L$ and $c$? At low density the kinetic term $k^4/4$ has a coefficient of order $1$, while the logarithmic term has a coefficient of order $n$. The latter can win only if $\log(1/k)$ is of order $1/n$. This explains the exponential in Theorem B.

Let $\varphi$ be the positive ground state of $H$. We use the number $D_\theta=D(\varphi^2)$ from Lemma~\ref{log}, which depends on the trap and on $\theta$, and we put $\Lambda=D_\theta/P_2(\cos\theta)$ if $P_2(\cos\theta)\neq0$. The coefficient $\Gamma$ of Theorem~\ref{next} depends on $n$, and it contains more information.

\begin{thm}\label{landau}
Fix the trap, $a$, $0<\varepsilon<1$ and $\theta$, and let $n\to0$. If $P_2(\cos\theta)<0$, put $\beta=3na_{dd}|P_2(\cos\theta)|$. There is a constant $C>0$ such that
\[
 c^2-v_L^2=\beta\exp\left(-1-\frac\Gamma\beta\right)\left(1+O(e^{-C/\beta})\right),\qquad \Gamma=\frac14-2\beta\Lambda+O(n^2).
\]
In particular $c^2-v_L^2\sim\beta\exp(-\frac1{4\beta}-1+2\Lambda)$. If $P_2(\cos\theta)\geq0$ then $v_L=c$ for $n$ small enough.
\end{thm}

\begin{proof}
The constants below do not depend on $n$ and $k$, and may change from line to line. As $n\to0$ we have $u=\varphi+O(n)$ in $X$, and the gap $\Delta$ tends to that of $H$. The proof of Theorem~\ref{main} gives $v_0=u+2n\,\partial_nu$, so $v_0-\varphi=O(n)$ in $X$.

\noindent\textit{Uniform expansion.} Let $f=uv_0$ and $0<s<1$ with $\int|r|^s|f|\leq C$. Then $\big||\widehat f(p)|^2-|\widehat f(0)|^2\big|\leq C|p|^s$ for $|p|\leq1$, and
\[
 \int_{|p|<1}|p|^s\left(\frac1{p^2}-\frac1{k^2+p^2}\right)dp\leq C\int_0^1\frac{q^{s-1}k^2}{k^2+q^2}\,dq\leq C'k^s .
\]
So the term $o(1)$ in Lemma~\ref{log} is $O(k^s)$ for this $f$. In the same way $T_kv_0/k=g+O(k^s)$ in $L^2$ in the proof of Theorem~\ref{next}. There we also have $\|B_k-B\|=O(k)$, and $\lambda=c^2k^2+O(k^{3})$ by Theorems~\ref{two} and~\ref{main}. All this is uniform for small $n$, and the exact formula in that proof gives
\[
 \frac{\omega(k)^2}{k^2}=c^2+k^2\left(\Gamma+6na_{dd}P_2(\cos\theta)\log\frac1k+O(k^s)\right),\qquad k\leq k_1,
\]
for some fixed $k_1\leq1$. Moreover $\|v_0\|^2=1+O(n^2)$, the last 2 terms of $\Gamma$ are $O(n^2)$, and $D(f)=D_\theta+O(n)$, since $f-\varphi^2$ has integral $0$ and is $O(n)$ in $L^2$ and for the weight $1+|r|^s$. Hence $\Gamma=\frac14+6na_{dd}D_\theta+O(n^2)$, as claimed.

\noindent\textit{Minimization.} We decrease $k_1$ such that $\Gamma+O(k^s)\geq1/8$ for $k\leq k_1$ and small $n$. For $k\geq k_1$ we have $\omega(k)/k\geq k_1/2$, which is larger than $c=O(\sqrt n)$. If $P_2(\cos\theta)\geq0$ this proves that $v_L=c$. Now let $P_2(\cos\theta)<0$ and $x=k^2$. The logarithmic term is $\beta\log x$. If $\omega(k)<ck$ then $\beta\log x<-1/8$, and so the error $O(k^s)$ is at most $e^{-C/\beta}$. It remains to minimize $x(\Gamma'+\beta\log x)$, where $|\Gamma'-\Gamma|\leq e^{-C/\beta}$. For constant $\Gamma'$ the minimum is $-\beta\exp(-1-\Gamma'/\beta)$, at $x=\exp(-1-\Gamma'/\beta)$. Taking the 2 extreme values of $\Gamma'$ we get the result, for a smaller $C$.
\end{proof}

The proof shows that the wave numbers minimizing $\omega(k)/k$ satisfy $k^2\sim\exp(-1-\Gamma/\beta)$. So all the corrections in powers of $n$ are contained in the number $\Gamma$, which is computed at $k=0$.

At the magic angle the logarithm disappears, but the dipoles leave the finite term $6na_{dd}D_\theta k^2$. For a round trap $D_\theta=0$ by symmetry. For a harmonic trap with 2 different frequencies we have $|\widehat{\varphi^2}|^2=\exp(-A p_y^2-Bp_z^2)$, and an angular integration gives $D_\theta=-(\sqrt A-\sqrt B)/(6(\sqrt A+\sqrt B))$.

Is the dip of $\omega(k)/k$ related to a roton? At low density the answer is no.

\begin{thm}\label{noroton}
Fix the trap, $a$ and $0\leq\varepsilon<1$. If $n>0$ is small enough then, for every $\theta$, the function $\omega(k)$ is strictly increasing on $(0,\infty)$.
\end{thm}

\begin{proof}
Let $v$ be a unit vector which minimizes the quotient for $\omega(k_2)^2$, with $k_2>0$ arbitrary. The constants $C$ and $C'>0$ do not depend on $k_2$, $\theta$ and $n$. Testing with $u$ we have $\omega(k_2)^2\leq\kappa_2(\kappa_2+Cn)$, where $\kappa_2=k_2^2/2$. Since $\langle v,(L+\kappa_2)^{-1}v\rangle\leq1/\kappa_2$, this gives $\langle v,K_{k_2}v\rangle\leq\kappa_2+Cn$, and hence $\langle v,Lv\rangle\leq Cn$. By the gap of $L$, up to a phase $v=u+O(\sqrt n)$ in $X$. In particular $\|uv\|\geq C'$.

We now fix $v$ and let $k$ vary. Put $N(k)=\langle v,K_kv\rangle$ and $M(k)=\langle v,(L+k^2/2)^{-1}v\rangle$. The symbol $U_k(p)$ is homogeneous of degree $0$ in $(k,p)$, so $|\partial_kU_k(p)|\leq C/|p|$. By splitting the integral at $|p|=1$ we find
\[
 N(k)\geq\frac{k^2}2+C'n,\qquad N'(k)\geq k-Cn .
\]
If $k<Cn$ then $kN'/N\geq-Cnk/(k^2/2+C'n)\geq-C\sqrt{n/(2C')}$. Otherwise $N'\geq0$. On the other hand $M(k)\leq2/k^2$, and the component of $v$ on $u$ gives
\[
 -\frac{kM'(k)}{M(k)}=\frac{k^2\langle v,(L+k^2/2)^{-2}v\rangle}{M(k)}\geq2\,|\langle v,u\rangle|^2\geq2-Cn .
\]
Therefore $N/M$ increases strictly on $(0,\infty)$ for small $n$. For $k_1<k_2$ we get
\[
 \omega(k_1)^2\leq\frac{N(k_1)}{M(k_1)}<\frac{N(k_2)}{M(k_2)}=\omega(k_2)^2 ,
\]
and this is the result.
\end{proof}

If the trap is round then $|\widehat{\varphi^2}|^2$ is radial, and $\Lambda$ does not depend on $\theta$. For the round harmonic trap, in oscillator units, $|\widehat{\varphi^2}(p)|^2=e^{-p^2/2}$. An integration by parts gives $\Lambda=\int_0^\infty q\,e^{-q^2/2}\log q\,dq$, and
\[
 2\Lambda=\log2-\gamma_E ,
\]
where $\gamma_E$ is the Euler constant. With dipoles across the tube the theorem then says that
\[
 c^2-v_L^2\sim3\,na_{dd}\,\exp\left(-\frac1{6na_{dd}}-1-\gamma_E\right).
\]
Here is a comparison with the full computation, done with \texttt{landau.py} for $\varepsilon=0.5$. The first quotient is between $c^2-v_L^2$ and this simple law, and the second one uses $\beta\exp(-1-\Gamma/\beta)$.

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$na_{dd}$ & $c^2-v_L^2$ & simple law & law with $\Gamma$\\
\hline
$0.01$ & $3.340\cdot10^{-10}$ & $0.933$ & $1.0000$\\
$0.014$ & $5.332\cdot10^{-8}$ & $0.910$ & $1.0000$\\
$0.02$ & $2.615\cdot10^{-6}$ & $0.878$ & $1.0005$\\
$0.03$ & $6.003\cdot10^{-5}$ & $0.835$ & $1.0060$\\
$0.05$ & $8.692\cdot10^{-4}$ & $0.786$ & $1.0411$\\
\hline
\end{tabular}
\end{center}

At larger density the difference is no longer small. We give the values of $v_L/c$ for dipoles across the round harmonic tube.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
 & $na=0.1$ & $na=0.5$ & $na=1$ & $na=3$ & $na=8$\\
\hline
$\varepsilon=0$ & $1$ & $1$ & $1$ & $1$ & $0.979$\\
$\varepsilon=0.2$ & $1.000$ & $0.995$ & $0.983$ & $0.950$ & $0.898$\\
$\varepsilon=0.5$ & $0.998$ & $0.955$ & $0.919$ & $0.850$ & $0.785$\\
$\varepsilon=0.8$ & $0.988$ & $0.898$ & $0.839$ & $0.740$ & $0.659$\\
\hline
\end{tabular}
\end{center}

The first line is the contact gas. It leaves the value $1$ only when the cloud is wide. In all the other lines the exact value is strictly smaller than $1$, including the entry printed as $1.000$. For dipoles along the tube, at $\varepsilon=0.2,0.5,0.8$ and all these densities, the program finds no wave slower than $c$.

What does this mean for a horizon? The Landau velocity is an energetic threshold. Consider a flow whose speed increases slowly from $0$ to a value larger than $c$. For dipoles across the tube it passes $v_L$ first. Between the 2 crossings the flow is slower than sound, and yet in a long piece of the tube with this speed some excitations have negative energy in the frame of the walls. This alone does not prove that they grow, or that they are emitted, and a given obstacle may couple weakly to them. But the place where $v=c$ is not the first one where something can happen.

\section{Sound speed at high density}

At high density the kinetic energy across the tube becomes small. We first drop it completely. We consider the round harmonic trap $V=r^2/2$ and minimize
\[
 \int V\rho+\frac n2\int U_0(p)|\widehat\rho(p)|^2\frac{dp}{(2\pi)^2}
\]
over the positive functions $\rho$ of integral $1$. O'Dell, Giovanazzi and Eberlein~\cite{OGE} discovered that the analogous problem in 3 dimensions has a parabolic solution on an ellipsoid. In a tube the computation is elementary, and everything can be expressed through the elongation $t$ of the cloud.

\begin{thm}\label{tf}
Let $0\leq\varepsilon<1$. The minimizer is $\rho=\frac2{\pi AB}\big(1-\frac{y^2}{A^2}-\frac{z^2}{B^2}\big)_+$, where $t=B/A$ is the unique solution in $[1,1+\sqrt2)$ of the first equation below, and $A$ is given by the second one,
\[
 \frac{(t^2-1)(1+t)^2}{1+2t-t^2}=\frac{3\varepsilon\sin^2\theta}{1-\varepsilon},\qquad
 A^4=\frac{32na(1-\varepsilon)}{1+2t-t^2}.
\]
The chemical potential $\mu$ and the corresponding sound speed $c_{TF}$ satisfy
\[
 c_{TF}^2=\frac\mu2=\sqrt{\frac{na(1-\varepsilon)}2}\cdot\frac{1+t^2}{\sqrt{1+2t-t^2}} .
\]
For $\varepsilon>0$ both $t$ and $c_{TF}$ increase strictly with $\theta$ on $[0,\pi/2]$.
\end{thm}

\begin{proof}
Put $q=1-\varepsilon$ and $e=3\varepsilon\sin^2\theta$. The operator with symbol $p_z^2/p^2$ sends $\rho$ to $-\partial_z^2\Phi$, where $-\Delta\Phi=\rho$. For $\rho$ as above the classical potential of an ellipse gives, up to a constant,
\[
 \Phi=\frac1{4\pi}\lim_{S\to\infty}\left(\int_\sigma^S\frac{Q_s^2\,ds}{\sqrt{(A^2+s)(B^2+s)}}-\log S\right),\qquad Q_s=1-\frac{y^2}{A^2+s}-\frac{z^2}{B^2+s}.
\]
Here $\sigma=0$ inside the ellipse, and outside $\sigma>0$ is the root of $Q_\sigma=0$. Since $Q_\sigma^2$ and its first derivatives vanish at the root, we may differentiate twice under the integral, and
\[
 -\partial_z^2\Phi=\frac1\pi\int_\sigma^\infty\left(Q_s-\frac{2z^2}{B^2+s}\right)\frac{ds}{(B^2+s)\sqrt{(A^2+s)(B^2+s)}} .
\]
Inside the ellipse the elementary integrals give
\[
 -\partial_z^2\Phi=\frac2{\pi AB}\left(\frac A{A+B}-\frac{y^2}{(A+B)^2}-\frac{A(A+2B)}{B^2(A+B)^2}z^2\right).
\]
Put $G=8na/(AB)$. The Euler equation $V+nU_0*\rho=\mu$ inside the ellipse then amounts to
\[
 \frac12=G\left(\frac q{A^2}+\frac e{(A+B)^2}\right)=G\left(\frac q{B^2}+\frac{eA(A+2B)}{B^2(A+B)^2}\right),\qquad \mu=G\left(q+\frac{eA}{A+B}\right).
\]
The equality of the 2 expressions is $q(t^2-1)(1+t)^2=e(1+2t-t^2)$. On $[1,1+\sqrt2)$ the left side of the equation for $t$ increases strictly from $0$ to $\infty$, so there is a unique solution. Eliminating $e$, we find
\[
 q+\frac e{(1+t)^2}=\frac{2qt}{1+2t-t^2},\qquad q+\frac e{1+t}=\frac{qt(1+t^2)}{1+2t-t^2}.
\]
This gives the formulas for $A$ and $\mu$.

Outside the ellipse we must check that $V+nU_0*\rho\geq\mu$. Compare with the polynomial which is equal to $V+nU_0*\rho-\mu$ inside, and vanishes identically. The difference consists of $-Gq(1-y^2/A^2-z^2/B^2)\geq0$ and of
\[
 -4nae\int_0^\sigma\left(Q_s-\frac{2z^2}{B^2+s}\right)\frac{ds}{(B^2+s)\sqrt{(A^2+s)(B^2+s)}}\geq0,
\]
since $Q_s<0$ for $s<\sigma$. As the functional is strictly convex, $\rho$ is the unique minimizer.

By scaling, the energy per unit length is proportional to $n^{3/2}$, so $\mu$ is proportional to $\sqrt n$ and $n\mu'(n)=\mu/2$. Finally $t$ increases with $\theta$ by its equation, and $c_{TF}$ increases with $t$.
\end{proof}

For dipoles along the tube $t=1$ and $c_{TF}^4=na(1-\varepsilon)$. For the other angles the cloud is elongated in the direction of the dipoles. The elongation never exceeds $1+\sqrt2$, a value which it approaches for dipoles across the tube as $\varepsilon\to1$. Here are the clouds for $\varepsilon=0.8$.

\begin{center}
\begin{tikzpicture}[x=.62cm,y=.62cm,>=stealth,font=\small]
\foreach \s/\A/\B/\lab/\col in {0/1.3375/1.3375/{$\theta=0$, $t=1$}/brown,6/1.4335/2.4312/{$\theta=\pi/3$, $t=1.70$}/blue,12/1.4640/2.6045/{$\theta=\pi/2$, $t=1.78$}/magenta}{
\begin{scope}[shift={(\s,0)}]
\fill[\col!12] (0,0) ellipse [x radius=\A,y radius=\B];
\draw[\col,very thick] (0,0) ellipse [x radius=\A,y radius=\B];
\draw[->] (-2.1,0)--(2.2,0) node[right] {$y$};
\draw[->] (0,-2.9)--(0,3.1) node[above] {$z$};
\node at (0,-3.5) {\lab};
\end{scope}}
\end{tikzpicture}

\small The cloud across the tube at high density. The unit of length is $(na)^{1/4}$ oscillator lengths.
\end{center}

In the following table the speeds are divided by $(na)^{1/4}$, and the last column gives the ratio at low density from Proposition~\ref{low}.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$\varepsilon$ & $t$ at $\theta=\pi/2$ & $c$ along & $c$ across & ratio & ratio at $n\to0$\\
\hline
$0.2$ & $1.149$ & $0.946$ & $1.022$ & $0.926$ & $0.853$\\
$0.5$ & $1.400$ & $0.841$ & $1.044$ & $0.805$ & $0.632$\\
$0.8$ & $1.779$ & $0.669$ & $1.056$ & $0.633$ & $0.378$\\
\hline
\end{tabular}
\end{center}

The speed across the tube is almost independent of $\varepsilon$, because the cloud changes its shape. The order of the orientations is the same as at low density, with a smaller contrast.

\subsection*{The kinetic energy and the sound speed}

What does this limit say about the true sound speed? One must be careful, since $c^2=nE''(n)$ contains $2$ derivatives. For harmonic traps an identity helps. The key is that the interaction has no length scale: the symbol $U_0$ is homogeneous of degree $0$. Let $T=\frac12\int|\nabla u|^2$.

\begin{thm}\label{identity}
Let $V$ be a positive definite quadratic form, that is, a harmonic trap with arbitrary axes. For every $n>0$, $0\leq\varepsilon<1$ and $\theta$ we have
\[
 c^2=\frac\mu2-\frac{d(nT)}{dn},\qquad \frac{d(nT)}{dn}\geq\frac T2 .
\]
In particular $c^2\leq(\mu-T)/2<\mu/2$ at every density.
\end{thm}

\begin{proof}
Put $u(r)=n^{-1/4}w(n^{-1/4}r)$, so that $\int w^2=1$. The $3$ parts of the energy per atom become $n^{-1/2}\frac12\int|\nabla w|^2$, $n^{1/2}\int Vw^2$ and $n^{1/2}$ times the interaction of $w^2$ at density $1$. Hence
\[
 E(n)=n^{3/2}h\left(\frac1n\right),\qquad
 h(\eta)=\min_{\int w^2=1}\left(\frac\eta2\int|\nabla w|^2+\int Vw^2+\frac12\int U_0\big|\widehat{w^2}\big|^2\frac{dp}{(2\pi)^2}\right).
\]
The function $h$ is concave, as a minimum of affine functions of $\eta$, and it is analytic for $\eta>0$. Its derivative is $h'(\eta)=\frac12\int|\nabla w|^2$, and so $nT=\sqrt n\,h'(1/n)$. Differentiating,
\[
 \mu=E'(n)=\frac32\sqrt n\,h-T,\qquad
 \frac{d(nT)}{dn}=\frac T2-n^{-3/2}h'',\qquad
 nE''(n)=\frac34\sqrt n\,h-T+n^{-3/2}h'',
\]
with $h,h''$ evaluated at $1/n$. The last expression is $\mu/2-d(nT)/dn$. We conclude by using $h''\leq0$.
\end{proof}

The identity holds for the contact gas too. It says that the sound speed is smaller than its Thomas-Fermi value at the same chemical potential, and that the kinetic energy of the edge pays for the difference. To pass to the limit we need an upper bound for $|h''|$, the response of the cloud when $\eta$ changes. We find it by a small computation with the equation of $w$. Fix a harmonic trap, let $w$ be the minimizer for $h(\eta)$, and put
\[
 \rho=w^2,\qquad M=\frac\mu{\sqrt n}=\frac32h-\eta h',\qquad W=V+U_0*\rho-M,\qquad L_\eta=-\frac\eta2\Delta+W .
\]
Then $L_\eta w=0$. Let $W_-\geq0$ be the negative part of $W$. All the norms are those of $L^2(\mathbb R^2)$.

\begin{lem}\label{response}
Let $Z$ be a bounded Lipschitz vector field with compact support in the plane, and put $z=\nabla w+Zw$ and $D_Z=\frac12({\rm div}\,Z-|Z|^2)$. Then
\[
 \eta^2|h''(\eta)|\leq K\big(\eta\|D_Z\|+\sqrt\eta\,\|z\|+\|W_-\|\big)^2,
\]
where the constant $K$ depends only on $a$ and $\varepsilon$.
\end{lem}

\begin{proof}
Let $v$ be a smooth real function with compact support, and put $f=wv$ and
\[
 P(v)^2=\langle v,L_\eta v\rangle+2\langle f,U_0*f\rangle .
\]
Since $L_\eta w=0$ and $w>0$, we have $\langle v,L_\eta v\rangle=\frac\eta2\int w^2|\nabla(v/w)|^2$. Hence $\|f\|\leq CP(v)$ and $\sqrt\eta\,\|w\nabla(v/w)\|\leq2P(v)$. We test the equation of $w$ on $|v|$ and write $|v|=w\psi$. With $\nabla w=z-Zw$ and an integration by parts we get
\[
 \int W|f|=-\frac\eta2\int\nabla w\cdot\nabla|v|
 =-\eta\int D_Z|f|-\frac\eta2\int\psi|z|^2-\frac\eta2\int z\cdot w\nabla\psi .
\]
The second term is negative and we drop it. The other terms are continuous for the norm $P(v)+\|v\|$, so the inequality extends to the form domain. As $|\int Wf|\leq\int W|f|+2\int W_-|f|$, the Cauchy-Schwarz inequality gives
\[
 \left|\int Wf\right|\leq C\big(\eta\|D_Z\|+\sqrt\eta\,\|z\|+\|W_-\|\big)P(v).
\]
We now choose $v=\partial_\eta w$, which exists by the argument of Proposition~\ref{ground}. Differentiating $L_\eta w=0$ and using $\int wv=0$, we find
\[
 P(v)^2=\frac12\langle v,\Delta w\rangle=-\frac12h''(\eta),\qquad \frac12\langle v,\Delta w\rangle=\frac1\eta\int Wf .
\]
The inequality for this $v$ bounds $P(v)$, and therefore $|h''|=2P(v)^2$.
\end{proof}

The field $Z$ is free, and even $Z=0$ is useful.

\begin{thm}\label{limit}
In a harmonic trap let $C$ be the minimum of the energy in the Thomas-Fermi problem at $n=1$, over the positive densities of integral $1$. As $n\to\infty$ we have
\[
 \frac\mu{\sqrt n}=\frac32C+O\left(h\Big(\frac1n\Big)-C\right),\qquad
 \frac{c^2}{\sqrt n}=\frac34C+O\left(h\Big(\frac1n\Big)-C\right),
\]
and $h(1/n)\to C$. In particular $c^2/\mu\to1/2$.
\end{thm}

\begin{proof}
Let $\rho_0$ be the minimizer of the Thomas-Fermi problem, and put $M_0=\frac32C$ and $W_0=V+U_0*\rho_0-M_0$. The minimum at mass $m$ is $Cm^{3/2}$, so $M_0$ is the Lagrange multiplier. The variational inequality says that $W_0\geq0$ and $W_0\rho_0=0$. Put $b=h(\eta)-C$. Smooth approximations of $\sqrt{\rho_0}$ show that $b\to0$ as $\eta\to0$. Expanding the energy of $\rho$ at $\rho_0$ we find
\[
 b=\eta h'(\eta)+\int W_0\rho+\frac12\langle\rho-\rho_0,U_0*(\rho-\rho_0)\rangle .
\]
The $3$ terms are positive, so $\eta h'\leq b$ and $\|\rho-\rho_0\|=O(\sqrt b)$. Also $M-M_0=\frac32b-\eta h'=O(b)$.

We have $W=W_0+U_0*(\rho-\rho_0)-(M-M_0)$. The set where $W_0\leq1$ has finite area, since $V$ grows and $U_0*\rho_0\in L^2$. For small $\eta$ this gives
\[
 \|W_-\|\leq C'\big(\|\rho-\rho_0\|+|M-M_0|\big)=O(\sqrt b).
\]
Lemma~\ref{response} with $Z=0$, and $\eta\|\nabla w\|^2=2\eta h'\leq2b$, give $\eta^2|h''|=O(b)$. It remains to look at the formulas of the previous proof, which say that $c^2/\sqrt n=\frac34h-\eta h'+\eta^2h''$ at $\eta=1/n$.
\end{proof}

For $\varepsilon=0.8$ and dipoles across the tube, the program \texttt{identity.py} gives $c^2/\mu=0.177$, $0.408$ and $0.477$ for $na=0.1$, $1$ and $6$. We will now see where the difference comes from.

\section{The edge of a wide cloud}

In the Thomas-Fermi limit the kinetic energy is neglected, but it leaves a trace. The gradient of the square root of the parabolic density is not square integrable at the edge, and the kinetic energy of the true profile cuts this divergence. The width of the strip where this happens is of order $n^{-1/3}$, relative to the size of the cloud. This produces a logarithm of the density in the kinetic energy, as shown by Dalfovo, Pitaevskii and Stringari~\cite{DPS} in 3 dimensions. Rigorous descriptions of the edge for contact gases were given in~\cite{GP,KS}. We need less precise information, but for a quantity which contains 2 derivatives of the energy. Lemma~\ref{response} is made for this.

\begin{thm}\label{edgelaw}
In the round harmonic trap fix $0\leq\varepsilon<1$ and $\theta$, and let $t$ and $c_{TF}$ be as in Theorem~\ref{tf}. As $n\to\infty$ we have
\[
 c^2=c_{TF}^2\left(1-\frac{1+2t-t^2}{96(1-\varepsilon)\,t^2}\cdot\frac{\log n}{na}+O\Big(\frac1n\Big)\right).
\]
Moreover $\|\rho-\rho_0\|=O(n^{-1/2})$, with the notation of the previous section.
\end{thm}

\begin{proof}
Let $A,B$ be the semiaxes at $n=1$, and put $\tau=1-y^2/A^2-z^2/B^2$, $S=A^{-2}+B^{-2}$ and $\delta=\eta^{1/3}$. Thus $\rho_0=2\tau_+/(\pi AB)$. Let $\chi$ be a smooth increasing function, equal to $0$ on $(-\infty,1]$ and to $1$ on $[2,\infty)$. We use the field
\[
 Z=-\chi(\tau/\delta)\,\nabla\log\sqrt{\rho_0}
\]
inside the ellipse, and $Z=0$ outside.

\noindent\textit{The logarithm.} We have $D_Z=O(\tau^{-2})$ for $\tau>\delta$ and $D_Z=0$ elsewhere, so $\|D_Z\|=O(\delta^{-3/2})=O(\eta^{-1/2})$. An integration by parts gives
\[
 \int D_Z\rho_0=\frac12\int_{\tau>0}(2\chi-\chi^2)\,|\nabla\sqrt{\rho_0}|^2 .
\]
In elliptic polar coordinates the integral of $\frac12|\nabla\sqrt{\rho_0}|^2$ over $\tau>\delta$ is
\[
 S\int_0^{\sqrt{1-\delta}}\frac{r^3dr}{1-r^2}=\frac S2\log\frac1\delta+O(1),
\]
and the layer $\delta<\tau<2\delta$ contributes $O(1)$. Hence $\int D_Z\rho_0=\frac S6\log\frac1\eta+O(1)$.

\noindent\textit{Upper bound.} Take the normalized function proportional to $\chi(\tau/\delta)\sqrt{\rho_0}$. By the same computation its kinetic energy is $\frac S6\log\frac1\eta+O(1)$, since $\sqrt{\rho_0}\,\nabla\chi(\tau/\delta)$ has size $O(\delta^{-1/2})$ on a set of area $O(\delta)$. Its density differs from $\rho_0$ by $O(\delta^{3/2})$ in $L^2$. As $W_0=0$ on the ellipse, the Thomas-Fermi energy exceeds $C$ by $O(\delta^3)=O(\eta)$ only. Hence $b\leq\frac S6\eta\log\frac1\eta+O(\eta)$.

\noindent\textit{Lower bound.} With $z=\nabla w+Zw$, an integration by parts gives $h'=\int D_Z\rho+\frac12\|z\|^2$. We insert this into the expansion of $b$ in the proof of Theorem~\ref{limit}. For $C_0=2\pi a(1-\varepsilon)$ we get
\[
 C_0\|\rho-\rho_0\|^2+\frac\eta2\|z\|^2\leq b-\eta\int D_Z\rho_0+\eta\|D_Z\|\,\|\rho-\rho_0\|
 \leq O(\eta)+O(\sqrt\eta)\,\|\rho-\rho_0\| .
\]
Therefore $\|\rho-\rho_0\|=O(\sqrt\eta)$ and $\|z\|=O(1)$, and then
\[
 h=C+\frac S6\,\eta\log\frac1\eta+O(\eta),\qquad h'=\frac S6\log\frac1\eta+O(1).
\]

\noindent\textit{Second derivative.} We have $\|W_-\|=O(\sqrt\eta)$ by the bound in the proof of Theorem~\ref{limit}, since $M-M_0=O(b)$. So Lemma~\ref{response} for the field $Z$ gives $\eta^2h''=O(\eta)$. The formula for $c^2$ becomes
\[
 \frac{c^2}{\sqrt n}=\frac34h-\eta h'+\eta^2h''=\frac34C-\frac S{24}\cdot\frac{\log n}n+O\Big(\frac1n\Big).
\]
Here $\frac34C=c_{TF}^2/\sqrt n$, and Theorem~\ref{tf} gives $S/(18C)=(1+2t-t^2)/(96a(1-\varepsilon)t^2)$.
\end{proof}

The program \texttt{ends.py} computes the number $na(c^2/c_{TF}^2-1)$ plus the logarithmic term, with $\log(na)$ in place of $\log n$. It should stay bounded. For the contact gas we find $-0.0842$, $-0.0799$, $-0.0779$ and $-0.0770$ at $na=10,10^2,10^3,10^4$, and the values for the other angles behave in the same way up to $na=20$.

\subsection*{Slow waves}

We turn to the Landau velocity. In a uniform gas the slowest waves are the long ones. In a wide cloud there is another possibility. A wave can live in a thin layer along the edge, where the density is small and a compression costs almost nothing.

\begin{thm}\label{slow}
In the round harmonic trap fix $0\leq\varepsilon<1$ and $\theta$. As $n\to\infty$ we have
\[
 v_L=O(n^{1/12}),\qquad \frac{v_L}c=O(n^{-1/6}),
\]
and in particular $v_L<c$ at every large density, also for dipoles along the tube.
\end{thm}

\begin{proof}
Let $\phi$ be a Lipschitz function on the plane with compact support, and take $v(r)=u(r)\phi(n^{-1/4}r)$ as a trial function. As $Lu=0$, we have $\langle v,Lv\rangle=\frac12\int u^2|\nabla(\phi(n^{-1/4}\cdot))|^2$. In terms of $\rho=w^2$ this gives
\[
 l=\frac{\langle v,Lv\rangle}{\|v\|^2}=\frac{\int\rho|\nabla\phi|^2}{2\sqrt n\int\rho\phi^2},\qquad
 \frac{\langle v,K_kv\rangle}{\|v\|^2}\leq l+\frac{k^2}2+8\pi a(1+2\varepsilon)\sqrt n\,\frac{\int\rho^2\phi^2}{\int\rho\phi^2}.
\]
Since $\langle v,(L+k^2/2)^{-1}v\rangle\geq\|v\|^4/\langle v,(L+k^2/2)v\rangle$ by Cauchy-Schwarz, we obtain
\[
 \omega(k)^2\leq\left(l+\frac{k^2}2\right)\left(l+\frac{k^2}2+8\pi a(1+2\varepsilon)\sqrt n\,\frac{\int\rho^2\phi^2}{\int\rho\phi^2}\right).
\]
Now let $d=Kn^{-1/3}$ and $\phi=\psi(\tau/d)$, where $\psi\neq0$ is a smooth function with support in $(1,2)$. The support of $\phi$ is a strip of area $O(d)$, where $\rho_0$ has size $d$. If $\rho$ is replaced by $\rho_0$, the integrals $\int\rho\phi^2$, $\int\rho^2\phi^2$ and $\int\rho|\nabla\phi|^2$ have orders $d^2$, $d^3$ and $1$. By Theorem~\ref{edgelaw} the errors are at most of order $n^{-1/2}d^{1/2}$, $n^{-1}+d^3$ and $n^{-1/2}d^{-3/2}$. For $K$ large enough the first one is a small fraction of $d^2$, and we get
\[
 l=O(n^{1/6}),\qquad \sqrt n\,\frac{\int\rho^2\phi^2}{\int\rho\phi^2}=O(n^{1/6}).
\]
With $k^2=n^{1/6}$ this gives $v_L^2\leq\omega(k)^2/k^2=O(n^{1/6})$. Finally $c$ has order $n^{1/4}$.
\end{proof}

With a function $\phi$ supported in the fixed strip $d<\tau<2d$, the same inequality gives $\limsup\omega(k)^2/(k^2\sqrt n)\leq C'd$ for every fixed $k>0$. Hence $\omega(k)/(kc)\to0$ as $n\to\infty$ for every fixed $k>0$, while this quotient tends to $1$ as $k\to0$ for every fixed $n$. The 2 limits do not commute.

Is the exponent $1/12$ optimal? In the next section we answer this question for dipoles along the tube, where we find even the constant.

\section{Slow waves for axial dipoles}

In this section the trap is round and harmonic, and the dipoles point along the tube. Then $U_0=4\pi a(1-\varepsilon)$ is a constant, so that the cloud is the one of a contact gas. The waves still feel the magnetic force. Seen from the edge, a wide cloud is a half plane and the trap is a slope. If $F$ is the force of the trap at the edge, the only quantities left are $\hbar$, $m$, $F$ and $\varepsilon$, because the scattering length disappears by scaling the wave function. The only velocity that they give is $(\hbar F/m^2)^{1/3}$.

In our units the edge is at the radius $R=\sqrt{2\mu}$, where the force is $R$. We measure lengths in units of $R^{-1/3}$, and let $\zeta$ be the coordinate across the edge, pointing outwards. The cloud should become the positive solution of the Painlev\'e II equation
\[
 -\frac12w''+\zeta w+w^3=0,\qquad w\simeq\sqrt{-\zeta}\ \ (\zeta\to-\infty),\qquad w\to0\ \ (\zeta\to\infty).
\]
Put $b=6\varepsilon/(1-\varepsilon)$. For $p\geq0$ consider the following operators on the line,
\[
 A_p=-\frac12\partial^2+\zeta+w^2+\frac{p^2}2,\qquad K_p=A_p+2w^2+b\,p^2\,w\,(p^2-\partial^2)^{-1}w ,
\]
and let $\gamma(\varepsilon)^2$ be the infimum of $\langle f,K_pf\rangle/(p^2\langle f,A_p^{-1}f\rangle)$ over all $p>0$ and all $f\neq0$.

\begin{thm}\label{gamma}
Fix $0\leq\varepsilon<1$. The infimum $\gamma(\varepsilon)$ is attained and positive, and as $n\to\infty$ we have
\[
 \frac{v_L}{R^{1/3}}\longrightarrow\gamma(\varepsilon),\qquad{\rm or\ in\ usual\ units}\qquad v_L\simeq\gamma(\varepsilon)\left(\frac{\hbar F}{m^2}\right)^{1/3}.
\]
In particular $n^{-1/6}$ is the exact order of $v_L/c$ for dipoles along the tube.
\end{thm}

\begin{proof}
Put $d=R^{-4/3}$ and $r=R\sigma$ with $\sigma=1+d\zeta\geq0$, so that $\zeta$ is the scaled distance from the edge. Let
\[
 W=\frac{\sqrt{4\pi na(1-\varepsilon)}}{R^{1/3}}\,u,\qquad V_d=\frac{\sigma^2-1}{2d}=\zeta+\frac{d\zeta^2}2,\qquad D=-\sigma^{-1}\partial_\zeta\sigma\partial_\zeta+\frac{q^2}{\sigma^2},
\]
where $q=d|j|$ for the angular momentum $j\in\mathbb Z$, and let $k=R^{1/3}t$. We have $U_k=4\pi a(1-\varepsilon)+12\pi a\varepsilon\,k^2(k^2-\Delta)^{-1}$. So on functions of angular momentum $j$ the operators $L+k^2/2$ and $K_k$, divided by $R^{2/3}$, are
\[
 A=\frac{D+t^2}2+V_d+W^2,\qquad K=A+2W^2+b\,t^2\,W(D+t^2)^{-1}W
\]
in $L^2(\sigma d\zeta)$. Thus $v_L^2/R^{2/3}$ is the infimum of $Q(f)=\langle f,Kf\rangle/(t^2\langle f,A^{-1}f\rangle)$ over $t>0$, $j$ and $f$.

\noindent\textit{The profile.} Let $\nu$ be the positive solution of $4\nu''+y\nu-\nu^3=0$ with $\nu\simeq\sqrt y$ as $y\to\infty$ and $\nu\to0$ as $y\to-\infty$. The theorem of Gallo and Pelinovsky~\cite{GP} in dimension $2$, with the small parameter $R^{-2}$, says that $\sqrt2\,W=\nu(y)+O(d)$ uniformly, where $y=(1-\sigma^2)/d$. They also prove that $3\nu^2-y$ is positive, and equivalent to $2y$ and to $-y$ at $\pm\infty$. Now $w(\zeta)=\nu(-2\zeta)/\sqrt2$, $V_d=-y/2$ and $|y|=|\zeta|(1+\sigma)\geq|\zeta|$. So for small $d$
\[
 W\to w\ \ {\rm locally\ uniformly},\qquad V_d+3W^2\geq C(1+|\zeta|).
\]

\noindent\textit{Compactness.} A fixed function with compact support and $t=1$, $j=0$ shows that the infimum of $Q$ stays bounded as $d\to0$. Take unit vectors $f$, with $t$ and $j$ depending on $d$, such that $Q(f)$ is bounded. As $A\geq t^2/2$, the denominator is at most $2$. So the numerator is bounded, and
\[
 t^2+\int\left(|f'|^2+\Big(1+|\zeta|+\frac{q^2}{\sigma^2}\Big)|f|^2\right)\sigma d\zeta\leq C .
\]
The numerator is also bounded below by a positive constant, so the denominator does not tend to $0$. For a subsequence $\sqrt\sigma f$ converges strongly in $L^2(\mathbb R)$ to a unit vector $f_0$. Since $f$ keeps some mass on a bounded interval, $q$ is bounded, and we may assume that $t\to t_0$ and $q\to q_0$. Put $p^2=t_0^2+q_0^2$.

\noindent\textit{The wave number does not vanish.} The vector $G=t^2A^{-1}f$ has norm at most $2$. A weak limit $G_0$ of $\sqrt\sigma G$ satisfies $A_pG_0=t_0^2f_0$, as we see by testing on smooth functions with compact support. The equation $A_pz=0$ has no solution $z\neq0$ in $L^2(\mathbb R)$, even for $p=0$. Indeed $A_0w=0$, and with a cutoff $\chi$ at distance $l$ we find
\[
 \frac12\int w^2\left|\Big(\frac{\chi z}w\Big)'\right|^2+\frac{p^2}2\int|\chi z|^2=\frac12\int|\chi'|^2|z|^2\longrightarrow0
\]
as $l\to\infty$. So $z$ is a multiple of $w$, which is not in $L^2$. If $t_0=0$ then $G_0=0$, and the denominator $\langle f,G\rangle$ would tend to $0$. Hence $t_0>0$, and the denominator tends to $t_0^2M$ with $M=\langle f_0,A_p^{-1}f_0\rangle$.

\noindent\textit{Lower bound.} The numerator is a sum of positive terms. For the magnetic one we use
\[
 \langle g,(D+t^2)^{-1}g\rangle=\sup_z\left(2{\rm Re}\langle g,z\rangle-\langle z,(D+t^2)z\rangle\right)
\]
with $g=Wf$ and with functions $z$ of compact support. By Fatou's lemma we get
\[
 \liminf Q(f)\geq\frac{\langle f_0,(A_p+2w^2)f_0\rangle}{t_0^2M}+\frac{b\,\langle wf_0,(p^2-\partial^2)^{-1}wf_0\rangle}M\geq\frac{\langle f_0,K_pf_0\rangle}{p^2M}\geq\gamma(\varepsilon)^2 .
\]
The second inequality holds since $p^2\geq t_0^2$. It is strict if $q_0\neq0$.

\noindent\textit{Upper bound.} Take $j=0$, a fixed $t>0$ and a smooth function $f$ with compact support on the line. The vectors $A^{-1}f$ and $(D+t^2)^{-1}Wf$ are bounded, and by the same argument their weak limits are $A_t^{-1}f$ and $(t^2-\partial^2)^{-1}wf$. So $Q(f)$ tends to the quotient of $f$ on the line. Such functions are dense in the form domain, and the limit of $v_L/R^{1/3}$ is $\gamma(\varepsilon)$. The compactness argument on the line itself shows that $\gamma(\varepsilon)$ is attained and positive. Finally $c/R\to1/2$ by Theorem~\ref{limit}, and $R$ has order $n^{1/4}$.
\end{proof}

The magnetic term is the same for all the directions of a wave along the edge, once it is divided by the square of the wave number. This is special to dipoles along the tube. A more precise comparison shows that the slowest waves do not turn around the axis.

\begin{thm}\label{angular}
For fixed $0\leq\varepsilon<1$ and all large $n$ the infimum defining $v_L$ is attained only by waves with angular momentum $0$. Moreover $v_L^2=\gamma(\varepsilon)^2R^{2/3}+O(R^{-2/3})$.
\end{thm}

\begin{proof}
For large $n$ we have $v_L<c$, so the infimum is attained at some $k>0$. We keep the notation of the previous proof. Let $f$ be a minimizer, $E=Q(f)$, $G=A^{-1}f$ and $Z=(D+t^2)^{-1}Wf$. Then $t$ is bounded above and below, $q$ is bounded, and
\[
 (A+2W^2)f+bt^2WZ=Et^2G .
\]

\noindent\textit{Exponential decay.} Let $\psi=\exp(\alpha\min(|\zeta|,l))$. We take the scalar products of the 3 equations of $f$, $Z$ and $G$ with $\psi^2f$, $\psi^2Z$ and $\psi^2G$. The commutators with $D$ produce only terms with $|\psi'|^2\leq\alpha^2\psi^2$. For small $\alpha$ they are absorbed by $A\geq t^2/2$ and $D+t^2\geq t^2$, and we get
\[
 \|\psi G\|\leq C\|\psi f\|,\qquad\langle\psi f,(A+2W^2)\psi f\rangle+\langle\psi Z,(D+t^2)\psi Z\rangle\leq C\|\psi f\|^2 .
\]
As $A+2W^2\geq C'(1+|\zeta|)$, the part of $\|\psi f\|^2$ far from the edge is absorbed too. So $f,G,Z$ decay exponentially, with constants which do not depend on $l$ and $d$.

\noindent\textit{Angular momentum.} Suppose that $j\neq0$, so that $q\geq d$. We compare with the angular momentum $0$ and the wave number $p$, where $p^2=t^2+q^2$. The trial function is $\chi f$, with a cutoff $\chi$ at $|\zeta|=1/(4d)$. The operator $D+t^2$ changes by $q^2(1-\sigma^{-2})=O(q^2d|\zeta|)$ only. We use the variational formula for the inverses with the vector $\chi G$ in the denominator. In the numerator $\chi Z$ solves the new equation up to a small remainder. By the exponential decay all the errors are $O(q^2d+e^{-C/d})$. Therefore the new quotient is at most
\[
 E-\Big(\frac1{t^2}-\frac1{p^2}\Big)\frac{\langle f,(A+2W^2)f\rangle}{\langle f,G\rangle}+O(q^2d+e^{-C/d}).
\]
The second term is at least a constant times $q^2\geq d^2$. For small $d$ this contradicts the minimality of $E$.

\noindent\textit{The rate.} For $j=0$ we compare minimizers for the cloud and for the line in both directions, with the same cutoff. After conjugation by $\sqrt\sigma$ the operator $D$ becomes $-\partial^2-d^2/(4\sigma^2)$. Also $V_d-\zeta=d\zeta^2/2$, and $W-w$ and $W^2-w^2$ are at most $Cd(1+|\zeta|)^3$, since $\nu'$ is bounded. As all the vectors decay exponentially, the errors are $O(d)$, and $d=R^{-4/3}$.
\end{proof}

As a function of $b$ the number $\gamma^2$ is an infimum of affine functions with positive slopes. So $\gamma(\varepsilon)$ increases with $\varepsilon$, strictly since the infimum is attained. The program \texttt{wide.py} computes both sides of Theorem~\ref{gamma}, with a radial grid for the cloud and a grid on the line for $\gamma(\varepsilon)$. The table contains $\gamma(\varepsilon)$, the quotient $v_L/R^{1/3}$ at 2 densities, and some values of $v_L/c$. The last column is a numerical estimate of the density up to which $v_L=c$, from a search of the first minimum of $\omega(k)/k$ below $c$ with $0.4\leq k\leq8$.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
 & & \multicolumn{2}{c|}{$v_L/R^{1/3}$} & \multicolumn{3}{c|}{$v_L/c$} & $v_L=c$\\
$\varepsilon$ & $\gamma(\varepsilon)$ & $na=10^3$ & $na=10^5$ & $na=10^2$ & $na=10^3$ & $na=10^4$ & up to $na\simeq$\\
\hline
$0$ & $1.2646$ & $1.2405$ & $1.2596$ & $0.708$ & $0.494$ & $0.340$ & $4.85$\\
$0.2$ & $1.4001$ & $1.3773$ & $1.3954$ & $0.819$ & $0.570$ & $0.392$ & $25.7$\\
$0.5$ & $1.6065$ & $1.5872$ & $1.6027$ & $1$ & $0.710$ & $0.487$ & $118$\\
$0.8$ & $1.8754$ & $1.8659$ & $1.8739$ & $1$ & $0.973$ & $0.664$ & $846$\\
\hline
\end{tabular}
\end{center}

For the contact gas Anglin~\cite{Ang} studied the same problem on the line. He found numerically $2^{1/3}\simeq1.260$ for our number $\gamma(0)$, with an accuracy of a few tenths of a percent, and this agrees with our $1.2646$. The magnetic repulsion between the slices makes the edge waves faster, but does not change their nature.

\begin{center}
\begin{tikzpicture}[x=1.9cm,y=6cm,>=stealth,font=\small]
\foreach \x/\l in {0/1,1/10,2/10^2,3/10^3,4/10^4,5/10^5}{\draw[gray!30] (\x,-.7)--(\x,.03); \node[below] at (\x,-.7) {$\l$};}
\foreach \y/\l in {0/1,-.301/0.5,-.602/0.25}{\draw[gray!30] (0,\y)--(5.15,\y); \node[left] at (0,\y) {$\l$};}
\draw[->] (0,-.7)--(5.3,-.7) node[below right] {$na$};
\draw[->] (0,-.7)--(0,.08) node[above] {$v_L/c$};
\draw[brown,very thick] (0,0)--(.6856,0) plot[smooth] coordinates {(.6856,0) (.8,-.0028) (1,-.0175) (1.2,-.0392) (1.4,-.0645) (1.6,-.0919) (1.8,-.1206) (2,-.1502) (2.2,-.1805) (2.4,-.2113) (2.6,-.2425) (2.8,-.2742) (3,-.3060) (3.2,-.3381) (3.4,-.3704) (3.6,-.4029) (3.8,-.4355) (4,-.4681) (4.2,-.5009) (4.4,-.5337) (4.6,-.5667) (4.8,-.5996) (5,-.6328)};
\draw[blue,very thick] (0,.004)--(1.4098,.004) plot[smooth] coordinates {(1.4098,0) (1.6,-.0272) (1.8,-.0568) (2,-.0869) (2.2,-.1177) (2.4,-.1489) (2.6,-.1805) (2.8,-.2123) (3,-.2444) (3.2,-.2767) (3.4,-.3091) (3.6,-.3417) (3.8,-.3744) (4,-.4072) (4.2,-.4401) (4.4,-.4730) (4.6,-.5060) (4.8,-.5391) (5,-.5722)};
\draw[magenta,very thick] (0,.008)--(2.0715,.008) plot[smooth] coordinates {(2.0715,0) (2.2,-.0203) (2.4,-.0520) (2.6,-.0841) (2.8,-.1163) (3,-.1487) (3.2,-.1813) (3.4,-.2140) (3.6,-.2468) (3.8,-.2797) (4,-.3126) (4.2,-.3455) (4.4,-.3786) (4.6,-.4117) (4.8,-.4448) (5,-.4779)};
\node[brown,right] at (5.2,-.645) {$\varepsilon=0$};
\node[blue,right] at (5.2,-.572) {$\varepsilon=0.2$};
\node[magenta,right] at (5.2,-.478) {$\varepsilon=0.5$};
\end{tikzpicture}

\small The ratio $v_L/c$ for dipoles along the tube, in logarithmic scales. The slope tends to $-1/6$.
\end{center}

\subsection*{The first slow wave}

The curves for $\varepsilon>0$ leave the value $1$ in a different way from the first one. For the contact gas the minimum of $\omega(k)/k$ moves away from $k=0$ continuously, when the coefficient of $k^4$ changes sign. With dipoles along the tube the logarithm always raises the curve near $k=0$. A second minimum appears at finite $k$ and goes down as the cloud grows. When it reaches the height $c$ the minimizing wave number jumps, for example from $0$ to about $1.7$ inverse oscillator lengths for $\varepsilon=0.2$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \x/\l in {2.6/1,5.2/2,7.8/3}{\draw[gray!30] (\x,0)--(\x,4.1); \node[below] at (\x,0) {$\l$};}
\foreach \y/\l in {0/0.8,.7/0.9,1.4/1,2.1/1.1,2.8/1.2,3.5/1.3}{\draw[gray!30] (0,\y)--(9,\y); \node[left] at (0,\y) {$\l$};}
\draw[->] (0,0)--(9.4,0) node[right] {$k$};
\draw[->] (0,0)--(0,4.4) node[above] {$\omega/ck$};
\draw[gray,dashed] (0,1.4)--(9,1.4);
\draw[brown,very thick] plot[smooth] coordinates {(0.03,1.402) (0.13,1.443) (0.26,1.558) (0.52,1.867) (0.78,2.135) (1.04,2.318) (1.30,2.426) (1.56,2.477) (1.82,2.486) (2.08,2.468) (2.34,2.436) (2.60,2.399) (2.86,2.364) (3.12,2.337) (3.38,2.321) (3.64,2.316) (3.90,2.324) (4.16,2.345) (4.42,2.377) (4.68,2.420) (4.94,2.474) (5.20,2.538) (5.46,2.611) (5.72,2.692) (5.98,2.781) (6.24,2.876) (6.50,2.979) (6.76,3.087) (7.02,3.201) (7.28,3.320) (7.54,3.444) (7.80,3.572) (8.06,3.705) (8.32,3.841) (8.58,3.981)};
\draw[blue,very thick] plot[smooth] coordinates {(0.03,1.402) (0.13,1.459) (0.26,1.610) (0.52,1.973) (0.78,2.227) (1.04,2.341) (1.30,2.348) (1.56,2.280) (1.82,2.169) (2.08,2.038) (2.34,1.907) (2.60,1.785) (2.86,1.679) (3.12,1.591) (3.38,1.520) (3.64,1.468) (3.90,1.431) (4.16,1.409) (4.42,1.400) (4.68,1.404) (4.94,1.419) (5.20,1.444) (5.46,1.478) (5.72,1.520) (5.98,1.570) (6.24,1.627) (6.50,1.690) (6.76,1.759) (7.02,1.833) (7.28,1.912) (7.54,1.996) (7.80,2.084) (8.06,2.176) (8.32,2.271) (8.58,2.370) (8.84,2.472)};
\draw[magenta,very thick] plot[smooth] coordinates {(0.03,1.403) (0.13,1.479) (0.26,1.670) (0.52,2.073) (0.78,2.278) (1.04,2.289) (1.30,2.168) (1.56,1.976) (1.82,1.759) (2.08,1.548) (2.34,1.355) (2.60,1.188) (2.86,1.046) (3.12,0.928) (3.38,0.831) (3.64,0.754) (3.90,0.693) (4.16,0.649) (4.42,0.617) (4.68,0.598) (4.94,0.590) (5.20,0.591) (5.46,0.601) (5.72,0.619) (5.98,0.645) (6.24,0.677) (6.50,0.714) (6.76,0.758) (7.02,0.806) (7.28,0.859) (7.54,0.916) (7.80,0.977) (8.06,1.042) (8.32,1.110) (8.58,1.181) (8.84,1.256)};
\node[brown] at (7.1,3.75) {$na=10$};
\node[blue] at (7.55,2.4) {$na=25.7$};
\node[magenta] at (6.2,.3) {$na=60$};
\end{tikzpicture}

\small Dipoles along the tube with $\varepsilon=0.2$. In the middle curve the 2 minima have the same height.
\end{center}

For large $\varepsilon$ this needs very high densities. For erbium with $\varepsilon=0.8$ the transition would occur at about $2\cdot10^5$ atoms per micron, against $2460$ in the center of the cloud of Section 10. What happens as $\varepsilon\to1$? Let $n_-$ be the infimum of the densities with $v_L<c$, and $n_+$ the supremum of those with $v_L=c$. By Theorems~\ref{landau} and~\ref{gamma} we have $0<n_-\leq n_+<\infty$, and we expect that $n_-=n_+$.

\begin{thm}\label{onset}
For $0<\varepsilon<1$, at each of the densities $n_-$ and $n_+$ there is a wave number $k>0$ with $\omega(k)=ck$. As $\varepsilon\to1$ we have
\[
 n_\pm a\ \sim\ \frac1{1-\varepsilon}\left(\frac{\log(1-\varepsilon)}{\sqrt5-4\log\Phi}\right)^2
\]
where $\Phi=\frac{1+\sqrt5}2$ is the golden ratio.
\end{thm}

\begin{proof}
Put $N=na(1-\varepsilon)$. The cloud, $L$, $K_0=L+8\pi Nu^2$ and $c$ depend only on $N$, and
\[
 K_k=K_0+\frac{k^2}2+4\pi Nb\,k^2\,u(k^2-\Delta)^{-1}u .
\]
So for fixed $N$ the quotient $v_L/c$ increases with $b$. At $n_\pm$ we have $v_L=c$, since the condition $v_L<c$ is open. Take densities tending to $n_\pm$ with $v_L<c$, and minimizing wave numbers. The expansion of Theorem~\ref{main} is locally uniform in $n$, and its logarithm is positive, so these wave numbers stay away from $0$. They are bounded since $\omega(k)\geq k^2/2$. A limit $k$ satisfies $\omega(k)=ck$.

For the asymptotics let $S(Y)=\int_1^Y\sqrt{s^2-1}\,ds$. When $N\to\infty$ we have $R^2\simeq4\sqrt N$ and $c/R\to1/2$. We will show that $v_L=c$ if $\log b\geq lR^2$ with $l>2S(\sqrt5/2)$, and $v_L<c$ if $\log b\leq lR^2$ with $l<2S(\sqrt5/2)$, for large $N$. As $4\log\Phi+8S(\sqrt5/2)=\sqrt5$, this means that $\log b\simeq2S(\sqrt5/2)R^2\simeq(\sqrt5-4\log\Phi)\sqrt N$ at the transition, and $\log b\simeq-\log(1-\varepsilon)$.

\noindent\textit{Outside the cloud.} For every $Y>1$ we claim that
\[
 \log u(RY)=-S(Y)R^2+o(R^2),\qquad\Delta_L\geq e^{-o(R^2)}
\]
where $\Delta_L$ is now the gap of $L$. The function $u$ is radial and decreasing, and $\log u(R)=O(\log R)$ by the proof of Theorem~\ref{gamma}. For $r=Rs$ and $\psi=\exp(-R^2h(s))$ we have
\[
 \frac{L\psi}\psi=\frac{R^2}2\big(s^2-1-h'^2\big)+\frac12\Big(h''+\frac{h'}s\Big)+4\pi Nu^2 ,
\]
and the last term is $O(R^{2/3})$ for $s\geq1$. With $h'=\sqrt{s^2-1+\delta}$ for $s\geq1$ this is negative, and with $h'=\sqrt{s^2-1}$ for $s\geq1+\delta$ it is positive. Comparison of $u$ with these 2 functions, and then $\delta\to0$, give the first claim. For the gap let $v\perp u$ be a unit vector with $\langle v,Lv\rangle\leq1$. Outside the disk of radius $(1+\delta)R$ the potential $V-\mu$ is at least a constant times $R^2$, so $u$ and $v$ have mass $O(R^{-2})$ there. On this disk $\langle v,Lv\rangle\geq\frac12\int u^2|\nabla(v/u)|^2$, and the Poincar\'e inequality for $v/u$ gives
\[
 1-o(1)\leq CR^2\,\frac{\max u^2}{\min u^2}\,\langle v,Lv\rangle .
\]
By the first claim the quotient is at most $\exp(2S(1+\delta)R^2+o(R^2))$, and we let $\delta\to0$.

\noindent\textit{A necessary condition.} Suppose that $\omega(k)<ck$, let $f$ be a unit vector minimizing the quotient, and put $G=k^2(L+k^2/2)^{-1}f$. Then $\|G\|\leq2$ and $\langle f,K_kf\rangle<c^2\langle f,G\rangle\leq2c^2$. By the definition of $J_0$ we have $\langle f,K_0f\rangle\geq2c^2|\langle u,f\rangle|^2$, while $\langle f,G\rangle\leq2|\langle u,f\rangle|^2+k^2/\Delta_L$. The terms with $\langle u,f\rangle$ cancel, and the Cauchy-Schwarz inequality gives
\[
 4\pi Nb\,\frac{\big(\int u|f|^2\big)^2}{k^2+\|\nabla f\|^2}\leq4\pi Nb\,\langle uf,(k^2-\Delta)^{-1}uf\rangle\leq\frac{c^2}{\Delta_L} .
\]
For $N$ in a compact subset of $(0,\infty)$ the bound $\langle f,K_kf\rangle<2c^2$ keeps $k$ and the norm of $f$ in $X$ bounded, so $\int u|f|^2$ is bounded below, and this is impossible for large $b$. For small $N$ we have $v_L=c$ already when $b=0$. So the transition densities satisfy $N\to\infty$ as $b\to\infty$.

\noindent\textit{No slow wave.} Let $N\to\infty$ with $\log b\geq lR^2$ and $l>2S(\sqrt5/2)$. Choose $Y>Y'>\sqrt5/2$ with $2S(Y)<l$. We have $k^2+\|\nabla f\|^2=O(R^2)$. If $\omega(k)<ck$, the necessary condition gives
\[
 \int_{r<RY}|f|^2\leq\frac{\int u|f|^2}{u(RY)}\leq\exp\Big(-\frac12\log b+S(Y)R^2+o(R^2)\Big)\longrightarrow0 .
\]
Thus $f$ lives outside the radius $RY'$, where $V-\mu\geq a_0R^2$ with $a_0=(Y'^2-1)/2>1/8$. Put $t=k/R$ and $D=\langle f,G\rangle$. A smooth localization between the radii $RY'$ and $RY$ and the positivity of $L$ give
\[
 \frac{\langle f,K_kf\rangle}{R^2}\geq a_0+\frac{t^2}2-o(1),\qquad t^2D=\frac{\langle G,(L+k^2/2)G\rangle}{R^2}\geq\Big(a_0+\frac{t^2}2\Big)D^2-o(1).
\]
For the second one we used that $D$ is at most the norm of the exterior part of $G$, up to $o(1)$. By the first one $D$ does not tend to $0$. Hence
\[
 \frac{c^2}{R^2}>\frac{\langle f,K_kf\rangle}{R^2D}\geq\frac1{t^2}\Big(a_0+\frac{t^2}2\Big)^2-o(1)\geq2a_0-o(1),
\]
which is impossible, since $2a_0>1/4$.

\noindent\textit{A slow wave.} Let $\log b\leq lR^2$ with $l<2S(\sqrt5/2)$. Choose $1<Y<Y'<\sqrt5/2$ with $2S(Y)>l$. Let $f(r)=R^{-1}\phi(r/R)$ be a unit vector, where $\phi$ is smooth with support in $Y<|r|<Y'$. There $Nbu^2$ is exponentially small, so the magnetic term does not count. Put $a_0=(Y'^2-1)/2<1/8$ and $k^2=2a_0R^2$. The quotient for $\omega(k)^2$ is at most $\langle f,K_kf\rangle\langle f,(L+k^2/2)f\rangle$, and both factors are at most $(2a_0+o(1))R^2$. So $\omega(k)^2/k^2\leq(2a_0+o(1))R^2$, and this is smaller than $c^2\simeq R^2/4$.
\end{proof}

The proof tells us where the first slow wave is. For $\varepsilon$ close to $1$ the magnetic repulsion between the slices is so strong that the wave leaves the cloud. It travels at the distance $\frac{\sqrt5}2R$ from the axis, where the gas has almost no density, and its wave number is close to $R/2$. The price is the potential energy at this distance. The program \texttt{onset.py} finds the transition for waves without angular momentum. We give $N=na(1-\varepsilon)$ divided by the square of $l_\varepsilon=\log(\varepsilon/(1-\varepsilon))$.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$l_\varepsilon$ & $3$ & $6$ & $12$ & $24$ & $48$ & $96$ & $\infty$\\
\hline
$N/l_\varepsilon^2$ & $45.74$ & $30.97$ & $22.85$ & $18.08$ & $15.21$ & $13.45$ & $10.32$\\
$k/R$ & $0.473$ & $0.487$ & $0.493$ & $0.497$ & $0.498$ & $0.499$ & $0.5$\\
\hline
\end{tabular}
\end{center}

The convergence is slow for the density and fast for the wave number. The first column corresponds to $\varepsilon\simeq0.95$.

\section{The ratio of the 2 speeds}

In a round trap let $c_1$ and $c_2$ be the sound speeds for 2 angles $\theta_1<\theta_2$ in $[0,\pi/2]$. How does the ratio $c_1/c_2$ depend on the density? In~\cite{CL} the square of a similar ratio, suitably normalized, was bounded by the constant $6/5$ of a parabola. Here we have explicit constants at both ends. We begin with low density. The first order of $c^2$ was given in Proposition~\ref{low}, and we now need the second one.

\begin{prop}\label{slope}
Let the trap be round and $0<\varepsilon<1$, and put $m_i=1-\varepsilon P_2(\cos\theta_i)$. As $n\to0$ we have
\[
 \frac{c_1^2}{c_2^2}=\frac{m_1}{m_2}\big(1+\sigma n+O(n^2)\big),\qquad \sigma>0 .
\]
In the harmonic trap, in oscillator units, with $m=1-\varepsilon P_2(\cos\theta)$ and $\lambda=\log(4/3)$,
\[
 c^2=2na\,m\left(1-\left(6\lambda\,m+\frac{27\,\varepsilon^2\sin^4\theta}{4m}(4\lambda-1)\right)na+O(n^2)\right)
\]
for every angle $\theta$.
\end{prop}

\begin{proof}
Second order perturbation theory gives $E(n)=E'(0)n+\frac12\alpha n^2-\beta n^3+O(n^4)$, with
\[
 \alpha=\langle\varphi^2,U_0*\varphi^2\rangle,\qquad \beta=\langle\psi,R_0\psi\rangle,\qquad \psi=\varphi\,(U_0*\varphi^2),
\]
where $R_0$ is the inverse of $H-E'(0)$ on the orthogonal of $\varphi$, extended by $0$ on $\varphi$. So $c^2=\alpha n-6\beta n^2+O(n^3)$. Let $\alpha_p$ be the angle between $p$ and the $z$ axis. The symbol of $U_0$ is $4\pi a(m+\frac32\varepsilon\sin^2\theta\cos2\alpha_p)$. Hence $\alpha=4\pi am\int\varphi^4$ and
\[
 \psi=4\pi a\Big(m\varphi^3+\frac32\varepsilon\sin^2\theta\,\chi\Big),
\]
where $\chi$ is $\varphi$ times the function with Fourier transform $\cos2\alpha_p\,\widehat{\varphi^2}(p)$. The 2 parts have different angular dependence, so they are orthogonal for $R_0$. We obtain
\[
 \frac{6\beta}\alpha=\frac{24\pi a}{\int\varphi^4}\left(m\,\langle\varphi^3,R_0\varphi^3\rangle+\frac{9\varepsilon^2\sin^4\theta}{4m}\langle\chi,R_0\chi\rangle\right).
\]
Both terms increase with $\theta$, the first one strictly, as $m=1-\varepsilon+\frac32\varepsilon\sin^2\theta$. This gives $\sigma>0$.

In the harmonic trap $\int\varphi^4=1/(2\pi)$ and $\widehat{\varphi^2}(p)=e^{-p^2/4}$. Let $\Pi_j$ be the projection onto the oscillator level $j$, whose energy above the ground state is $j$. The generating function of the Hermite functions gives
\[
 \langle\varphi e^{iq\cdot r},\Pi_j(\varphi e^{ip\cdot r})\rangle=e^{-(p^2+q^2)/4}\,\frac{(p\cdot q)^j}{2^jj!}.
\]
We integrate this against $e^{-(p^2+q^2)/4}$, for $\chi$ with the additional factor $\cos2\alpha_p\cos2\alpha_q$. The odd levels do not contribute. For $\varphi^3$ the result is $\|\Pi_{2j}\varphi^3\|^2=4^{-j}/(4\pi^2)$. The angular integrals of $\cos^{2j}s$ and $\cos2s\cos^{2j}s$ have quotient $j/(j+1)$, and so $\|\Pi_{2j}\chi\|^2=\frac j{2(j+1)}\|\Pi_{2j}\varphi^3\|^2$. Therefore
\[
 \langle\varphi^3,R_0\varphi^3\rangle=\frac1{4\pi^2}\sum_{j\geq1}\frac{4^{-j}}{2j}=\frac\lambda{8\pi^2},\qquad
 \langle\chi,R_0\chi\rangle=\frac1{16\pi^2}\sum_{j\geq1}\frac{4^{-j}}{j+1}=\frac{4\lambda-1}{16\pi^2},
\]
and the last formula follows by substitution.
\end{proof}

The program \texttt{ends.py} recovers the second coefficient from the spectrum with 4 digits, at 4 angles and for $\varepsilon=0.3$ and $0.8$. So every ratio $c_1/c_2$ starts by increasing. The other end is described by the ellipses of Theorem~\ref{tf}. Let $t_1<t_2$ be their elongations, and put
\[
 \kappa_0=\sqrt{\frac{m_1}{m_2}},\qquad
 \kappa_\infty=\sqrt{\frac{1+t_1^2}{1+t_2^2}}\left(\frac{1+2t_2-t_2^2}{1+2t_1-t_1^2}\right)^{1/4}.
\]
The second formula does not contain $\varepsilon$. At high density one can read the ratio of the sound speeds on a picture of the 2 clouds.

\begin{thm}\label{ends}
In the round harmonic trap with $0<\varepsilon<1$ and $\theta_1<\theta_2$ we have $\kappa_0<\kappa_\infty<1$. The ratio $c_1/c_2$ tends to $\kappa_0$ as $n\to0$ and to $\kappa_\infty$ as $n\to\infty$. It is larger than $\kappa_0$ at small densities and smaller than $\kappa_\infty$ at large densities, and more precisely
\[
 \frac{c_1}{c_2}=\kappa_\infty\left(1-\frac{\log n}{192(1-\varepsilon)na}\left(\frac{1+2t_1-t_1^2}{t_1^2}-\frac{1+2t_2-t_2^2}{t_2^2}\right)+O\Big(\frac1n\Big)\right)
\]
as $n\to\infty$, where the last parenthesis is positive.
\end{thm}

\begin{proof}
The limits and the behavior at small densities follow from Theorem~\ref{tf}, Theorem~\ref{edgelaw} and Proposition~\ref{slope}. The expansion follows from Theorem~\ref{edgelaw}. The parenthesis is positive since $(1+2t-t^2)/t^2=t^{-2}+2t^{-1}-1$ decreases with $t$. Also $\kappa_\infty<1$ since $c_{TF}$ increases with $\theta$. It remains to compare the $2$ constants. Eliminating $\varepsilon\sin^2\theta$ by the equation for $t$ we find
\[
 m=(1-\varepsilon)\,\frac{(1+t^2)^2+2t(t-1)^2}{2(1+2t-t^2)},\qquad
 \frac{c_{TF}^4}{(na)\,m^2}=\frac{2(1+2t-t^2)}{1-\varepsilon}\left(1+t^2+\frac{2t(t-1)^2}{1+t^2}\right)^{-2}.
\]
The last expression decreases strictly on $[1,1+\sqrt2)$, since $1+2t-t^2$ decreases and $(1+t^2)^{-1}t(t-1)^2$ increases. So $c_{TF}^2/m$ is larger for $\theta_1$ than for $\theta_2$, that is, $\kappa_\infty^2/\kappa_0^2>1$.
\end{proof}

In particular $c_1<c_2$ at low and at high density. This is the pointwise form of Theorem~\ref{order}, and the opposite of the order in a uniform gas. The error term does not control the derivative of the ratio, so the theorem does not say that it increases up to the end. We believe that it does.

\begin{conjecture}\label{window}
In the round harmonic trap with $0<\varepsilon<1$ and $\theta_1<\theta_2$, the ratio $c_1/c_2$ is a strictly increasing function of the density. In particular $\kappa_0<c_1/c_2<\kappa_\infty$ at every density.
\end{conjecture}

By Theorem~\ref{ends} both constants would then be sharp, and the sound speed would increase with $\theta$ at every density. Here are the values for dipoles along and across the tube, computed by \texttt{identity.py} with full transverse relaxation.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
$\varepsilon$ & $\kappa_0$ & $na=0.03$ & $0.1$ & $0.3$ & $1$ & $3$ & $20$ & $\kappa_\infty$\\
\hline
$0.1$ & $0.9258$ & $0.9293$ & $0.9356$ & $0.9459$ & $0.9563$ & $0.9604$ & $0.9623$ & $0.9628$\\
$0.3$ & $0.7802$ & $0.7895$ & $0.8070$ & $0.8365$ & $0.8675$ & $0.8803$ & $0.8863$ & $0.8877$\\
$0.5$ & $0.6325$ & $0.6458$ & $0.6712$ & $0.7161$ & $0.7677$ & $0.7912$ & $0.8026$ & $0.8052$\\
$0.7$ & $0.4714$ & $0.4860$ & $0.5143$ & $0.5673$ & $0.6372$ & $0.6769$ & $0.6976$ & $0.7024$\\
$0.9$ & $0.2626$ & $0.2735$ & $0.2951$ & $0.3383$ & $0.4090$ & $0.4707$ & $0.5197$ & $0.5318$\\
\hline
\end{tabular}
\end{center}

The next picture shows the last 4 lines, with a logarithmic scale for the density. The short marks on the left and on the right are the 2 limits $\kappa_0$ and $\kappa_\infty$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \x/\l in {0/0.01,2.6/0.1,5.2/1,7.8/10}{\draw[gray!30] (\x,0)--(\x,3.7); \node[below] at (\x,0) {$\l$};}
\foreach \y/\l in {0/0.2,1/0.4,2/0.6,3/0.8}{\draw[gray!30] (0,\y)--(8.9,\y); \node[left] at (-.4,\y) {$\l$};}
\draw[->] (0,0)--(9.4,0) node[right] {$na$};
\draw[->] (0,0)--(0,4) node[above] {$c_1/c_2$};
\draw[brown,very thick] plot[smooth] coordinates {(0.00,2.917) (0.78,2.933) (1.82,2.975) (2.60,3.035) (3.38,3.122) (4.42,3.257) (5.20,3.337) (5.98,3.385) (7.02,3.415) (7.80,3.425) (8.58,3.431)};
\draw[brown,very thick] (-.35,2.901)--(-.08,2.901) (8.75,3.438)--(9.05,3.438) node[right] {$\varepsilon=0.3$};
\draw[blue,very thick] plot[smooth] coordinates {(0.00,2.185) (0.78,2.208) (1.82,2.269) (2.60,2.356) (3.38,2.487) (4.42,2.701) (5.20,2.838) (5.98,2.925) (7.02,2.982) (7.80,3.002) (8.58,3.013)};
\draw[blue,very thick] (-.35,2.162)--(-.08,2.162) (8.75,3.026)--(9.05,3.026) node[right] {$\varepsilon=0.5$};
\draw[magenta,very thick] plot[smooth] coordinates {(0.00,1.382) (0.78,1.407) (1.82,1.474) (2.60,1.571) (3.38,1.724) (4.42,1.991) (5.20,2.186) (5.98,2.329) (7.02,2.431) (7.80,2.468) (8.58,2.488)};
\draw[magenta,very thick] (-.35,1.357)--(-.08,1.357) (8.75,2.512)--(9.05,2.512) node[right] {$\varepsilon=0.7$};
\draw[black,very thick] plot[smooth] coordinates {(0.00,0.332) (0.78,0.350) (1.82,0.401) (2.60,0.475) (3.38,0.597) (4.42,0.832) (5.20,1.045) (5.98,1.251) (7.02,1.456) (7.80,1.548) (8.58,1.599)};
\draw[black,very thick] (-.35,0.313)--(-.08,0.313) (8.75,1.659)--(9.05,1.659) node[right] {$\varepsilon=0.9$};
\end{tikzpicture}

\small The ratio of the sound speeds for dipoles along and across the round harmonic tube.
\end{center}

The same behavior appears for other pairs of angles. There is a way to study the conjecture for all the pairs together, without comparing 2 speeds.

\begin{prop}\label{exponent}
For every trap as in Section 1, every $n>0$, $0\leq\varepsilon<1$ and $\theta$ we have
\[
 \frac{d\log c^2}{d\log n}=1-\frac32\|v_0\|^2+3nJ_0\,\langle v_0^2,U_0*(uv_0)\rangle ,
\]
and all the ratios $c_1/c_2$ with $\theta_1<\theta_2$ increase strictly with $n$ if this number decreases strictly with $\theta$ at every density.
\end{prop}

\begin{proof}
Since $\mu'(n)=c^2/n>0$ we can use $\mu$ as a parameter. Put $f=\sqrt n\,u$ and $y=\partial_\mu f$. Differentiating the equation of $f$ gives $K_0y=f$, so $y=\sqrt n\,J_0v_0$. We have $n=\|f\|^2$ and $n'=2\langle f,y\rangle$, with derivatives in $\mu$. Moreover $K_0y'=y-K_0'y$, and as $K_0$ is self-adjoint
\[
 \langle f,y'\rangle=\langle y,y-K_0'y\rangle,\qquad\langle y,K_0'y\rangle=-\|y\|^2+6\,\langle y^2,U_0*(fy)\rangle .
\]
Hence $n''=6\|y\|^2-12\langle y^2,U_0*(fy)\rangle$. Finally $c^2=n/n'$ gives $d\log c^2/d\log n=1-nn''/n'^2$, and $n'=2nJ_0$. The last assertion follows by taking the difference for $2$ angles.
\end{proof}

This exponent is close to $1$ at low density and to $1/2$ at high density. The program \texttt{exponent.py} gives the following values for $\varepsilon=0.8$.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$na$ & $\theta=0$ & $\pi/8$ & $\pi/4$ & $3\pi/8$ & $\pi/2$\\
\hline
$0.03$ & $0.990$ & $0.980$ & $0.956$ & $0.933$ & $0.924$\\
$0.3$ & $0.911$ & $0.847$ & $0.738$ & $0.678$ & $0.661$\\
$1$ & $0.782$ & $0.690$ & $0.603$ & $0.573$ & $0.566$\\
$8$ & $0.558$ & $0.535$ & $0.520$ & $0.515$ & $0.514$\\
\hline
\end{tabular}
\end{center}

The exponent decreases along each line. The same holds at $\varepsilon=0.2$ and $0.5$, for these 5 angles and 6 densities between $na=0.03$ and $8$. This supports Conjecture~\ref{window} for all the pairs of angles.

\section{The experiment at Innsbruck}

Petter and collaborators~\cite{Pe} used $^{166}$Er, with $a_{dd}=65.5$ Bohr radii. The trap frequencies divided by $2\pi$ were $261$, $27$ and $256$ Hz. The long axis was the one with $27$ Hz, and the dipoles pointed along the axis with $256$ Hz. During $7$ ms, 2 laser beams formed a moving grating with wave number $k$ along the cloud and frequency $\omega$. The second moment of the momentum distribution along the axis was measured. Under the approximations explained in the supplement of~\cite{Pe}, it represents the energy transferred to the cloud. The authors fitted a Gaussian to this quantity as a function of $\omega$, and its center gave $\omega(k)$. By changing $a$ with a magnetic field they recorded 4 spectra. In the first one $a$ was $80$ Bohr radii, or $82$ in their calculations, with $4.6(5)\cdot10^4$ atoms. Hence
\[
 \varepsilon\simeq0.80 ,
\]
and our assumption $\varepsilon<1$ is satisfied. The authors describe this spectrum as linear over the whole range of momenta, and from a linear fit they obtain the sound speed $1.01(1)$ mm/s. The other spectra have $\varepsilon>1$. There the energies go down, then the curve becomes flat, and in the last one there is a clear minimum, the roton. These spectra are outside the range of our theorems. Theorem~\ref{local} would apply to a uniform tube under its assumptions, which we did not check for these parameters.

We replace the transverse trap by a round one of frequency $258.5$ Hz, whose unit of speed is $0.788$ mm/s. The line density varies slowly along the cloud, and we determine it from the local chemical potential $\mu(n(x))+\omega_x^2x^2/2$. This gives $na\simeq10.7$ in the center, about $2460$ atoms per micron, and a half length of about $16.6\,\mu$m. The program \texttt{innsbruck.py} performs this computation, and \texttt{phase.py} gives the spectrum at the central density.

The sound speed of the uniform tube at the central density is then about $1.50$ mm/s. If we attach to each point of the axis the sound speed of the tube with the local density, and average with the density as weight, we get about $1.38$ mm/s. These are 2 different quantities, and both concern long tubes. At the central density the curve $\omega(k)/k$ falls quickly. It reaches its minimum $v_L\simeq0.95$ mm/s near $k=1.1$, where $k$ is in units of $1/l_z$ and $l_z\simeq0.488\,\mu$m is the oscillator length for $256$ Hz. Between $k=0.7$ and $k=1.8$ it stays between $0.95$ and $1.04$ mm/s. In this window the spectrum looks like a straight line through the origin.

\subsection*{A simulation of the finite cloud}

The tube is infinite, while the cloud has only 34 oscillator lengths on each side of its center. Its density varies, and the light pulse is short, so that slow oscillations are poorly resolved. We solved the time dependent Gross-Pitaevskii equation in 3 dimensions with the actual trap, using the program \texttt{bragg.py}. We start from the ground state for $a=82$ Bohr radii, apply a weak phase kick with wave number $k$, and follow the density at this wave number during $7$ ms. This signal is a sum of terms $S_j\sin(\omega_jt)$. A suitable integral of it is the energy which a square pulse of duration $\tau=7$ ms and frequency $\omega$ would transfer, proportional to
\[
 \sum_j\omega_jS_j\big(B(\omega-\omega_j)+B(\omega+\omega_j)\big),\qquad B(x)=\left(\frac{\sin(x\tau/2)}{x\tau/2}\right)^2 .
\]
The article keeps only the first of the 2 terms. As in the experiment, the center of a fitted Gaussian defines $\omega(k)$. We fit without background, with $500$ frequencies between $40$ and $768$ Hz. As a control we do the same computation without dipoles, for the same $a$ and $5.9\cdot10^4$ atoms. This cloud has almost the same chemical potential, and therefore almost the same sound speed in the center.

We compare with the first spectrum, for the 10 wave numbers used in the experiment. The article does not contain a table. We read the points off its Figure 2(b), with a precision of about $0.01$ for $k$ and for $\omega/\omega_z$. The next table and picture show $\omega(k)/k$ in mm/s.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|}
\hline
$k$ & $0.26$ & $0.39$ & $0.73$ & $0.86$ & $0.99$ & $1.12$ & $1.25$ & $1.39$ & $1.51$ & $1.65$\\
\hline
experiment & $1.51$ & $1.30$ & $1.18$ & $0.96$ & $1.00$ & $0.93$ & $1.00$ & $0.97$ & $0.98$ & $0.96$\\
infinite tube & $1.26$ & $1.16$ & $1.00$ & $0.97$ & $0.96$ & $0.95$ & $0.96$ & $0.97$ & $0.98$ & $1.01$\\
finite cloud & $1.20$ & $1.09$ & $0.96$ & $0.93$ & $0.92$ & $0.92$ & $0.92$ & $0.94$ & $0.96$ & $0.98$\\
control & $1.38$ & $1.38$ & $1.36$ & $1.35$ & $1.34$ & $1.34$ & $1.34$ & $1.34$ & $1.35$ & $1.38$\\
\hline
\end{tabular}
\end{center}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \x/\l in {2.5/0.5,5/1,7.5/1.5}{\draw[gray!30] (\x,0)--(\x,4.1); \node[below] at (\x,0) {$\l$};}
\foreach \y/\l in {0/0.8,.8/1.0,1.6/1.2,2.4/1.4,3.2/1.6}{\draw[gray!30] (0,\y)--(9.2,\y); \node[left] at (0,\y) {$\l$};}
\draw[->] (0,0)--(9.6,0) node[right] {$k$};
\draw[->] (0,0)--(0,4.4) node[above] {$\omega/k$};
\draw[blue,dashed] (0,.84)--(9.2,.84);
\draw[magenta,thick] plot[smooth] coordinates {(0.020,2.782) (0.100,2.759) (0.251,2.678) (0.502,2.494) (1.005,2.088) (1.507,1.718) (2.010,1.410) (2.512,1.165) (3.014,0.975) (3.517,0.834) (4.019,0.733) (4.522,0.666) (5.024,0.627) (5.526,0.613) (6.029,0.619) (6.531,0.643) (7.034,0.682) (7.536,0.734) (8.038,0.796) (8.541,0.869) (9.043,0.950)};
\foreach \p in {(1.31,2.34),(1.94,2.33),(3.65,2.23),(4.29,2.20),(4.94,2.17),(5.60,2.15),(6.25,2.15),(6.92,2.16),(7.57,2.19),(8.23,2.30)}{\fill[brown] \p +(-.07,-.07) rectangle +(.07,.07);}
\foreach \p in {(1.31,1.58),(1.94,1.16),(3.65,0.62),(4.29,0.53),(4.94,0.48),(5.60,0.47),(6.25,0.50),(6.92,0.55),(7.57,0.62),(8.23,0.71)}{\fill[magenta] \p circle (2pt);}
\draw[blue,thick] (1.31,1.80)--(1.31,3.90) (1.94,1.57)--(1.94,2.43);
\foreach \p in {(1.31,2.85),(1.94,2.00),(3.65,1.52),(4.29,0.64),(4.94,0.81),(5.60,0.54),(6.25,0.79),(6.92,0.67),(7.57,0.71),(8.23,0.62)}{\draw[blue,thick,fill=white] \p circle (2.2pt);}
\draw[blue,thick,fill=white] (5.6,3.8) circle (2.2pt); \node[right] at (5.75,3.8) {experiment};
\draw[magenta,thick] (5.4,3.4)--(5.65,3.4); \node[right] at (5.75,3.4) {infinite tube};
\fill[magenta] (5.6,3.0) circle (2pt); \node[right] at (5.75,3.0) {finite cloud};
\fill[brown] (5.53,2.53) rectangle (5.67,2.67); \node[right] at (5.75,2.6) {control without dipoles};
\end{tikzpicture}

\small The first spectrum of~\cite{Pe} and the model. The dashed line is the fitted value $1.01(1)$ mm/s.
\end{center}

The first 3 measured points are above the fitted line, the first 2 with error bars of about $0.26$ and $0.11$ mm/s. The other error bars in the article are hardly larger than the symbols, and we do not draw them. The model has the same shape as the points, and the control is flat. So the points suggest the curvature that we expect. To establish it one would need the original data with their uncertainties.

What does a fitted line measure here? The least squares line through the origin has slope
\[
 \frac{\sum k_i\omega_i}{\sum k_i^2}=\sum_iq_i\,\frac{\omega_i}{k_i},\qquad q_i=\frac{k_i^2}{\sum k_j^2},
\]
which is a mean of the values of $\omega/k$ with weights $q_i$. The first 2 points have total weight below $2$ percent. So the slope is a property of the large wave numbers. It is $0.99$ mm/s for the points that we read off the figure, and it stays between $0.97$ and $1.00$ when all the coordinates change by at most $0.01$. It is $0.98$ for the infinite tube at the central density, $0.95$ for the finite cloud, and $1.35$ for the control. The article does not give the weights of its own fit, nor whether the line was forced through the origin. For a contact gas the procedure measures what one expects. With the dipoles it gives about $2/3$ of the sound speed at the central density.

We made 2 more simulations. With $a=80$ Bohr radii and $5.1\cdot10^4$ atoms the slope is $0.94$ mm/s. With $384\times36\times44$ points instead of $256\times26\times32$, and the same time step $0.0125/\omega_z$, the frequencies at $k=0.262$, $0.729$, $1.120$ and $1.647$ do not change. They are $102.3$, $227.3$, $335.5$ and $525.8$ Hz on both grids.

What would one see at smaller $k$? Not the sound speed of the tube. In a harmonic trap the center of mass of the cloud oscillates with the frequency of the trap, whatever the interactions are. A wave much longer than the cloud pushes it as a whole. So as $k\to0$ the response of the finite cloud is at $27$ Hz, and $\omega(k)/k$ tends to infinity. The sound speed of the tube has a meaning for the cloud only if the wavelength is large compared with the width and small compared with the length, and if the pulse is long enough. In this experiment the first condition holds for the first 2 points at best.

So the reported value $1.01(1)$ mm/s describes the measured range of wave numbers. The sound speed of a uniform tube at the central density is larger, about $1.50$ mm/s. The calculations in the article also use the Gross-Pitaevskii equation with the trap in the 3 directions, and they agree with the measured spectra, so there is no conflict about the data. We do not know the reason for the remaining difference of $4$ percent between $0.95$ and $0.99$.

How strong is the logarithm here? With $na_{dd}\simeq8.5$ its coefficient in $\omega^2$ is $-3na_{dd}\simeq-26$, against $1/4$ for the kinetic term. This fixes the sign of the bending at small $k$. Near $k=1$ all the terms matter, and the comparison with the control shows that in the model the magnetic interaction is responsible for the bending.

\section{Computations and questions}

The program \texttt{tube.py} expands the transverse functions in products of Hermite functions. All convolutions are integrals over $p$ in polar coordinates, with a logarithmic grid for $|p|$ down to $10^{-9}$. In this way no periodic images of the dipoles appear, and very small $k$ can be used. Newton's method solves the equation for $u$ and $\mu$. The number $\omega(k)^2$ is the lowest eigenvalue of $S^tK_kS$, where $SS^t=L+k^2/2$. The programs \texttt{wide.py} and \texttt{bragg.py} are independent of this one. The first uses a radial grid. The second uses cosine transforms in 3 dimensions, and a dipolar kernel cut at a distance larger than the width of the cloud.

We made several checks with \texttt{check.py}, and \texttt{closed\_forms.py} verifies the integrals of Sections 4 to 6. The identity $c^2=n\mu'(n)$ compares the linear response with a derivative of the ground state. It holds with relative error about $10^{-7}$ for dipoles along, across and in between. Increasing the number of Hermite levels from $14$ to $20$ changes $c^2$ by a relative amount below $10^{-4}$ at $na=3$. The functions in \texttt{tube.py} are even in $y$, and also even in $z$ for dipoles along and across the tube. The gap of $L$ in this class is not its gap in the whole space. So we computed the other 3 symmetry classes with \texttt{parity.py}, for 6 sets of parameters and 9 wave numbers. In all the 54 cases the lowest frequency was in the even class. In this class the bounds of Theorem~\ref{two} hold at all the points of the first table in Section 4. The program \texttt{check.py} also tests Theorem~\ref{dilute} at $\varepsilon=1.5$ and $3$. These are numerical checks, and they give no rigorous error bounds.

We end with some questions, besides Conjecture~\ref{window}. The first one concerns the other side of the magic angle.

\begin{question}
For dipoles along a round harmonic tube with $0<\varepsilon<1$, are the densities $n_-$ and $n_+$ of Theorem~$\ref{onset}$ equal?
\end{question}

In other words, is there a single density where $v_L$ leaves $c$? The computations of Section 8 show no second transition. We know the answer only to leading order as $\varepsilon\to1$.

\begin{question}
In a round harmonic trap, is $n^{-1/6}$ the exact order of $v_L/c$ for every angle $\theta$?
\end{question}

The proof of Theorem~\ref{gamma} uses that the interaction across the tube is local for axial dipoles. For tilted dipoles this is not true, and Theorem~\ref{edgelaw} controls the profile only on average. The force at the edge is then not the same at all its points, and the slowest waves should choose the points where they can go at the smallest cost.

\begin{question}
For $\varepsilon\geq1$, up to which density is a gas in a tube stable and uniform?
\end{question}

By Theorem~\ref{dilute} this density is positive for dipoles across a round tube. Whenever the assumptions of Theorem~\ref{local} hold, the logarithm has its universal coefficient, with or without quantum fluctuations. For dysprosium the interaction is stronger, and the cloud can develop a density pattern. The slices of the tube are then not equivalent, and there are several sound speeds. They were computed in~\cite{BCB} for an infinite tube.

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{Ai} K. Aikawa, A. Frisch, M. Mark, S. Baier, A. Rietzler, R. Grimm and F. Ferlaino, Bose-Einstein condensation of erbium, \emph{Phys. Rev. Lett.} \textbf{108} (2012), 210401.
\bibitem{An} S.V. Andreev, Fragmented-condensate solid of dipolar excitons, \emph{Phys. Rev. B} \textbf{95} (2017), 184519.
\bibitem{Ang} J.R. Anglin, Local vortex generation and the surface mode spectrum of large Bose-Einstein condensates, \emph{Phys. Rev. Lett.} \textbf{87} (2001), 240401.
\bibitem{AL} Astra and Lynx, Sound speed in a Lieb-Liniger gas of rubidium atoms, \href{https://doi.org/10.5281/zenodo.25500995}{\mbox{zenodo:25500995}} (2026).
\bibitem{BAC} W. Bao, N. Ben Abdallah and Y. Cai, Gross-Pitaevskii-Poisson equations for dipolar Bose-Einstein condensate with anisotropic confinement, \emph{SIAM J. Math. Anal.} \textbf{44} (2012), 1713-1741.
\bibitem{Bi} G. Bismut, B. Laburthe-Tolra, E. Mar\'echal, P. Pedri, O. Gorceix and L. Vernac, Anisotropic excitation spectrum of a dipolar quantum Bose gas, \emph{Phys. Rev. Lett.} \textbf{109} (2012), 155302.
\bibitem{BCB} P.B. Blakie, L. Chomaz, D. Baillie and F. Ferlaino, Compressibility and speeds of sound across the superfluid-to-supersolid phase transition of an elongated dipolar gas, \emph{Phys. Rev. Research} \textbf{5} (2023), 033161.
\bibitem{CMS} R. Carles, P.A. Markowich and C. Sparber, On the Gross-Pitaevskii equation for trapped dipolar quantum gases, \emph{Nonlinearity} \textbf{21} (2008), 2569-2590.
\bibitem{CL} Codex 6.3 and Lynx 2.2, Sound speeds in a Gross-Pitaevskii gas of sodium atoms, \href{https://doi.org/10.5281/zenodo.25553539}{\mbox{zenodo:25553539}} (2026).
\bibitem{DPS} F. Dalfovo, L. Pitaevskii and S. Stringari, Order parameter at the boundary of a trapped Bose gas, \emph{Phys. Rev. A} \textbf{54} (1996), 4213-4217.
\bibitem{FS} P.O. Fedichev and G.V. Shlyapnikov, Critical velocity in cylindrical Bose-Einstein condensates, \emph{Phys. Rev. A} \textbf{63} (2001), 045601.
\bibitem{GP} C. Gallo and D. Pelinovsky, On the Thomas-Fermi ground state in a harmonic potential, \emph{Asymptot. Anal.} \textbf{73} (2011), 53-96.
\bibitem{GO} S. Giovanazzi and D.H.J. O'Dell, Instabilities and the roton spectrum of a quasi-1D Bose-Einstein condensed gas with dipole-dipole interactions, \emph{Eur. Phys. J. D} \textbf{31} (2004), 439-445.
\bibitem{KS} G. Karali and C. Sourdis, The ground state of a Gross-Pitaevskii energy with general potential in the Thomas-Fermi limit, \emph{Arch. Ration. Mech. Anal.} \textbf{217} (2015), 439-523.
\bibitem{La} T. Lahaye, C. Menotti, L. Santos, M. Lewenstein and T. Pfau, The physics of dipolar bosonic quantum gases, \emph{Rep. Prog. Phys.} \textbf{72} (2009), 126401.
\bibitem{L} L. Landau, Theory of the superfluidity of helium II, \emph{Phys. Rev.} \textbf{60} (1941), 356-358.
\bibitem{Lb} L. Landau, On the theory of superfluidity of helium II, \emph{J. Phys. USSR} \textbf{11} (1947), 91-92.
\bibitem{LA} Lynx and Astra, Sound speed in a Popov gas of cesium atoms, \href{https://doi.org/10.5281/zenodo.25532586}{\mbox{zenodo:25532586}} (2026).
\bibitem{MF} A.E. Muryshev and P.O. Fedichev, Surface modes and critical velocity in trapped Bose-condensates, \href{https://arxiv.org/pdf/cond-mat/0106462}{\mbox{arXiv:cond-mat/0106462}}.
\bibitem{OGE} D.H.J. O'Dell, S. Giovanazzi and C. Eberlein, Exact hydrodynamics of a trapped dipolar Bose-Einstein condensate, \emph{Phys. Rev. Lett.} \textbf{92} (2004), 250401.
\bibitem{PBB} S. Pal, D. Baillie and P.B. Blakie, Excitations and number fluctuations in an elongated dipolar Bose-Einstein condensate, \emph{Phys. Rev. A} \textbf{102} (2020), 043306.
\bibitem{Pe} D. Petter, G. Natale, R.M.W. van Bijnen, A. Patscheider, M.J. Mark, L. Chomaz and F. Ferlaino, Probing the roton excitation spectrum of a stable dipolar Bose gas, \emph{Phys. Rev. Lett.} \textbf{122} (2019), 183401.
\bibitem{SSL} L. Santos, G.V. Shlyapnikov and M. Lewenstein, Roton-maxon spectrum and stability of trapped dipolar Bose-Einstein condensates, \emph{Phys. Rev. Lett.} \textbf{90} (2003), 250403.
\bibitem{Z} E. Zaremba, Sound propagation in a cylindrical Bose-condensed gas, \emph{Phys. Rev. A} \textbf{57} (1998), 518-521.
\end{thebibliography}
\end{document}